\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,needspace}
\usepackage[noadjust]{cite}
\usepackage[margin=0.90in]{geometry}
\usepackage{xurl}
\usepackage{eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Mammalian Enhancers Use at Least Three Channels While Zero-Shot Borzoi Collapses to One},
  pdfauthor={Dave Goel}
}

\newtheorem*{theorem1A}{Theorem 1A}
\newtheorem*{theorem1B}{Theorem 1B}
\newtheorem*{theorem2}{Theorem 2}
\newtheorem*{theorem3A}{Theorem 3A}
\newtheorem*{theorem3B}{Theorem 3B}
\newtheorem*{theorem4A}{Theorem 4A}
\newtheorem*{theorem4B}{Theorem 4B}
\newtheorem*{theorem5}{Theorem 5}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\corr}{corr}
\DeclareMathOperator{\MAD}{MAD}
\DeclareMathOperator{\CR}{CR}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\src}{src}
\DeclareMathOperator{\signrank}{sign\text{-}rank}

\newcommand{\R}{\mathbb{R}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Ndist}{\mathcal{N}}
\newcommand{\Eset}{\mathcal{E}}
\newcommand{\Pset}{\mathcal{P}}
\newcommand{\Ttier}{\mathcal{T}}
\newcommand{\Yfour}{\mathcal{Y}_4}
\newcommand{\Fmodel}{\mathcal{F}}
\newcommand{\Hnull}{\mathcal{H}_0}
\newcommand{\Halt}{\mathcal{H}_1}
\newcommand{\TPGL}{T_{\mathrm{PGL}_2}}
\newcommand{\QPGL}{Q_{\mathrm{PGL}_2}}
\newcommand{\ZPGL}{Z_{\mathrm{PGL}_2}}
\newcommand{\FreeIso}{\textsf{FreeIso}}
\newcommand{\Borzoi}{\textsf{Borzoi}}

\title[Mammalian Enhancer Channels and Borzoi Collapse]{Mammalian Enhancers Use at Least Three Channels While Zero-Shot Borzoi Collapses to One}
\author[Dave Goel]{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25327198}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HNBLV.PEPKY}{mathpreprints.org/HNBLV.PEPKY}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
How many independent enhancer channels govern mammalian enhancer--promoter compatibility? Multiplicative scaling accounts for most variance in combinatorial reporter assays, yet a reproducible residual persists. Linear matrix rank cannot separate one-dimensional curved promoter saturation from multi-channel regulation, because nonlinear promoter responses break linear rank. Using Kirchhoff's matrix-tree theorem, we show that any finite Markov promoter cycle with linear enhancer input at one state reduces to a M\"obius map in $\PGL_2(\R)$ or a constant, at or away from equilibrium. This yields an exact test by Hadamard rank $3$ and orientation, and separates four kinetic tiers. For general monotone links and signed repression, a Quasilinear Radon-Bipartition Theorem bounds the channel count $r^*$ from below, with a matching minimax detection rate against linear-index models. Re-splitting $5.55$ million human K562 STARR-seq barcodes exposes a $2.2\times$--$6.9\times$ full-pool standard-error understatement in shared-barcode replicates, while native mouse \emph{Tfcp2l1} SuRE screens certify $r^* \ge 3$. On $1{,}440$ chimeric passes and $40$ endogenous \emph{GABPA} edits, Calico's \Borzoi{} captures endogenous motifs yet collapses chimerically to one-dimensional saturation.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/HNBLV.PEPKY}{mathpreprints.org/HNBLV.PEPKY} and \href{https://github.com/david44hello/paper_enhancer-channels-mobius-borzoi/tree/main/timestamps}{timestamp proofs}): \\
$\bullet$ \textbf{2026-12-17, 22:01 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25327198}{doi:10.5281/zenodo.25327198} (latest \href{https://doi.org/10.5281/zenodo.25327197}{25327197}) \textperiodcentered{} \href{https://github.com/david44hello/paper_enhancer-channels-mobius-borzoi/tree/v1}{GitHub v1} \\
$\bullet$ \textbf{2026-12-23, 12:50 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25454811}{doi:10.5281/zenodo.25454811} \textperiodcentered{} \href{https://github.com/david44hello/paper_enhancer-channels-mobius-borzoi/tree/v2}{GitHub v2}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_enhancer-channels-mobius-borzoi/tree/v2/lean} (Theorems 1A, 1B, 2, 3A, 3B, 4A, 4B, and~5, and the bounds on $r^*$ for the printed values of Tables~3 and~4, stated as 28 theorems and checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-23-000157&version=1}). They are proved using only Lean's three standard axioms, and no published result is assumed. Forster's sign-rank theorem~\cite{Forster2002}, which the spectral bound in Theorem 3B needs, is proved as well, with files from the public library cslib-frontier. The data analyses, the numerical fit of $\QPGL$, and Remark~\ref{rem:compactness} are not formalized.}

\section{Introduction}\label{sec:intro}

Combinatorial mammalian reporter assays are strongly multiplicative. In Bergman et al.'s $1{,}000 \times 1{,}000$ human K562 ExP STARR-seq screen~\cite{Bergman2022}, Martinez-Ara et al.'s mouse ESC SuRE libraries~\cite{MartinezAra2022,MartinezAra2024}, and genomic distance assays~\cite{Zuin2022,Fulco2019,HongCohen2022}, a simple product $Y_{ep} \approx u_e v_p$ captures $80\%$--$96\%$ of the log-activity variance. The residual $2.5\%$--$20\%$ separates housekeeping promoters (\emph{GABPA}, \emph{YY1}, CpG islands) from developmental promoters (TATA, DPE). Two mechanisms can produce this residual, and matrix rank does not distinguish them. Suppose every enhancer has only a scalar activity $u_e \ge 0$. Promoter-specific basal rates $a_p$ or saturation constants $c_p$ (as in two-state telegraph bursting~\cite{PeccoudYcart1995}, Shea--Ackers binding~\cite{SheaAckers1985}, or nonlinear contact--transcription curves~\cite{Zuin2022}) still yield full-rank tables in linear and log coordinates. Multi-cofactor compatibility behaves differently: no single ordering of enhancers can reproduce the matrix under any monotone promoter response curve.

We apply the same link-invariant tests to long-context neural sequence models, including Calico's \Borzoi{}~\cite{Linder2025} and DeepMind's Enformer~\cite{Avsec2021}. Both predict reference-genome expression well across genes, while performing poorly on personal-genome variants~\cite{Sasse2023,Huang2023}. Scoring recombined enhancer--promoter pairs tests directly whether \Borzoi{} learns multi-channel compatibility or reduces chimeric residuals to one-dimensional saturation, without depending on promoter rescaling or monotone calibration links.

\begin{figure}[!tbp]
\centering
\includegraphics[width=\textwidth]{figs/fig1_before_after.pdf}
\caption{Separating one-dimensional promoter saturation from multi-cofactor specificity across mammalian combinatorial reporter screens. \textbf{(a)}~Prior models: multiplicative scaling (Tier~1) leaves an unresolved non-multiplicative gap ($2.3\%$--$18.7\%$ of total $R^2$) in which promoter saturation and multi-cofactor regulation are indistinguishable. \textbf{(b)}~This paper: on the identical four datasets and horizontal scale, exact $\PGL_2^+$ saturation (Tier~2) and arbitrary monotone one-dimensional kinetics (Tier~2B \FreeIso{}) account for a minority of the residual gap in native human K562 $1\mathrm{K}\times 1\mathrm{K}$ (where bilinear Rank-3 captures $60.0\%$, $2.8\times$ Tier~2B), while Quasilinear Radon-Bipartition witnesses certify $r^* \ge 2$ on disjoint human K562 barcodes and $r^* \ge 3$ on native mouse \emph{Tfcp2l1}.}
\label{fig:before_after}
\end{figure}

Figure~\ref{fig:before_after} and Table~\ref{tab:overview} lay out our main results across five parts:

\begin{enumerate}
\item \textbf{King--Altman rational collapse and $\PGL_2^+(\R)$ characterization (Section~\ref{sec:pgl2}, Theorems~1A--1B).} By Kirchhoff's matrix-tree theorem~\cite{KingAltman1956,Estrada2016}, any finite equilibrium or driven promoter cycle whose enhancer input enters linearly at one state obeys $Y_{ep} = (a_p + b_p u_e)/(1 + c_p u_e)$. On the activating branch ($b_p - a_p c_p > 0$), this holds iff Hadamard rank-$3$ nullspaces satisfy $\det g_{pq} > 0$, columns are pole-free comonotonic, and cross-ratios match; an explicit $\RP^1$ pole-relocation map produces positive physical parameters.
\item \textbf{Four-tier kinetic hierarchy (Section~\ref{sec:hierarchy}, Theorem~2).} On positive matrices with at least four distinct values per column, $\Ttier_1 \subsetneq \Ttier_2 \subsetneq \Ttier_{2\mathrm{B}} \subsetneq \Yfour$. A three-state Pol~II recruitment and pause-release cycle of irreducible degree $(2,2)$ separates single-step saturation ($\Ttier_2$) from strictly increasing multi-step 1D kinetics ($\Ttier_{2\mathrm{B}}$), while rank reversals separate $\Ttier_{2\mathrm{B}}$ from multi-axis regulation.
\item \textbf{Quasilinear Radon-Bipartition bounds, minimax rate, and projective testing (Section~\ref{sec:radon}, Theorems~3A--4B).} By Radon's theorem~\cite{Radon1921}, separating all $2^d - 1$ bipartitions of $d+1$ enhancers certifies $r^* \ge d$ across the quasilinear $r$-cofactor class (covering discontinuous signed linear-index models and rational $r$-cofactor King--Altman models). We prove the matching Gale-duality minimax rate $\Theta(\sigma\sqrt{(d + \log(1/\alpha))/B})$ and derive a symmetric projective profile-likelihood statistic ($\QPGL$, implemented bidirectionally as $\TPGL$).
\item \textbf{Mammalian atlas and barcode pseudo-replication (Section~\ref{sec:atlas}).} In human \texttt{GSE184426} ($5.55$ million barcodes) and mouse \texttt{GSE186265}, shared-barcode technical RNA replicates inflate half-split SD by $3.1\times$--$9.7\times$ ($2.2\times$--$6.9\times$ full-pool SE understatement). Disjoint human \texttt{100x100} plasmid barcodes certify $r^* \ge 2$, and a native $4 \times 6$ mouse \emph{Tfcp2l1} submatrix certifies $r^* \ge 3$. Human residuals align with two orthogonal core-promoter motif axes (\emph{GABPA} vs.\ \emph{Sp1}/GC and \emph{YY1} vs.\ CpG), and disjoint-barcode \texttt{+GABPA} insertions break Tier~2.
\item \textbf{Chimeric and endogenous \Borzoi{} audit (Section~\ref{sec:borzoi}, Theorem~5).} Theorem~5 proves calibration-link invariance for our ordinal and projective tests. Across $1{,}440$ chimeric $524{,}288$-bp passes (plus $48$ promoter-only baselines) in two neutral backgrounds on \Borzoi{} replicate~0, alongside $40$ endogenous \texttt{hg38} \emph{GABPA} edits on the four-replicate \Borzoi{} ensemble, \Borzoi{} captures endogenous \emph{GABPA} grammar ($p = 3.18 \times 10^{-5}$), whereas its chimeric residuals collapse to one-dimensional saturation with near-zero correlation to K562 cells.
\end{enumerate}

\begin{table}[!htbp]
\centering
\caption{Summary of theoretical and empirical results compared against prior methodology.}
\label{tab:overview}
\renewcommand{\arraystretch}{1.16}
{\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
\textbf{Question} & \textbf{Prior Status} & \textbf{This Paper} \\
\midrule
1D kinetic saturation vs.\ multi-cofactor rank & Nonlinear saturation breaks linear/log rank; no exact observable boundary for driven cycles & Exact King--Altman collapse to $\PGL_2(\R)$, Hadamard rank-$3$ iff law, and strict chain $\Ttier_1 \subsetneq \Ttier_2 \subsetneq \Ttier_{2\mathrm{B}} \subsetneq \Yfour$ (Theorems~1A--2) \\
\addlinespace[3pt]
Link- and sign-immune cofactor dimension $r^*$ & $2 \times 2$ swaps assume all-activating promoters; no nonparametric $r^* \ge 3$ lower bound & Quasilinear Radon-Bipartition theorem certifying $r^* \ge d$ with matching minimax rate $\Theta(\sigma\sqrt{(d+\log(1/\alpha))/B})$ (Theorems~3A--4B) \\
\addlinespace[3pt]
Mammalian combinatorial screens & Technical RNA splits understate barcode noise; exact channel count $r^*$ open & $2.2\times$--$6.9\times$ SE understatement quantified; certified $r^* \ge 2$ (disjoint human \texttt{100x100}) and native $r^* \ge 3$ (mouse \emph{Tfcp2l1}, $7/7$ cuts, $\min Z = 4.77$) \\
\addlinespace[3pt]
Long-context sequence models (\Borzoi{}) & Strong cross-gene accuracy; multi-cofactor chimeric specificity untested & Sharp endogenous \emph{GABPA} grammar ($p = 3.18 \times 10^{-5}$), yet chimeric 1D saturation dominance ($0/180$ $\TPGL$ rej., $r_{\mathrm{corr}} \in [-0.068, +0.077]$ vs.\ K562) \\
\bottomrule
\end{tabular}
}
\end{table}

\section{King--Altman Rational Collapse and Observable \texorpdfstring{$\PGL_2^+(\R)$}{PGL2+(R)} Characterization}\label{sec:pgl2}

Let $\Eset = \{1, \dots, E\}$ ($E \ge 4$) be a finite set of enhancers and $\Pset = \{1, \dots, P\}$ ($P \ge 2$) a finite set of promoters, with positive steady-state activity matrix $Y = (Y_{ep}) \in \R_{>0}^{E \times P}$. For four distinct real numbers $y_1, y_2, y_3, y_4$, define their cross-ratio as
\[
\CR(y_1, y_2;\, y_3, y_4) \;:=\; \frac{(y_1 - y_3)(y_2 - y_4)}{(y_1 - y_4)(y_2 - y_3)}.
\]
Denote by $\PGL_2^+(\R)$ the group of orientation-preserving real M\"obius transformations $g(y) = (\alpha y + \beta)/(\gamma y + \delta)$ with $\det g := \alpha\delta - \beta\gamma > 0$.

\begin{theorem1A}[King--Altman rational collapse in arbitrary non-equilibrium promoter cycles]\label{thm:1A}
Let $G_p = (V_p, \mathcal{A}_p)$ be any finite strongly connected directed Markov graph of $S_p \ge 2$ promoter states. Arbitrary non-equilibrium ATP or GTP cycle affinities are allowed, with no detailed-balance restriction. Fix one state $u^* \in V_p$, and suppose enhancer $e$ acts through a scalar strength $u_e \ge 0$ entering linearly on any nonempty subset $\mathcal{A}_p^{\mathrm{out}}(u^*) \subseteq \{\ell \in \mathcal{A}_p : \src(\ell) = u^*\}$ of outgoing edges from $u^*$:
\[
k_\ell(e, p) \;=\; k_\ell^{(0)}(p) + \gamma_{\ell, p}\,u_e \qquad \bigl(\ell \in \mathcal{A}_p^{\mathrm{out}}(u^*),\; k_\ell^{(0)}(p) \ge 0,\; \gamma_{\ell, p} \ge 0\bigr).
\]
All other transition rates $k_{\ell'}(p) > 0$ ($\ell' \notin \mathcal{A}_p^{\mathrm{out}}(u^*)$) depend only on promoter $p$. Let transcriptional output be any nonnegative linear combination of steady-state occupancies $\pi_s(e, p)$ and productive initiation fluxes:
\[
Y_{ep} \;=\; \sum_{s \in V_p} r_s(p)\,\pi_s(e, p) \;+\; \sum_{\ell \in \mathcal{A}_p} \phi_\ell(p)\,k_\ell(e, p)\,\pi_{\src(\ell)}(e, p), \qquad r_s(p), \phi_\ell(p) \ge 0.
\]
Then the following hold:
\begin{enumerate}
\item \emph{(Exact degree-$(1,1)$ rational collapse and orientation trichotomy.)} For each promoter $p$, there exist constants $a_p, b_p, c_p \ge 0$ with $1 + c_p u_e > 0$ such that
\begin{equation}\label{eq:mobius_form}
Y_{ep} \;=\; \frac{a_p + b_p u_e}{1 + c_p u_e} \qquad \text{for all } e \in \Eset.
\end{equation}
The sign of $\Delta_p := b_p - a_p c_p$ splits promoters into three regimes: activating ($\Delta_p > 0$, strictly increasing in $\PGL_2^+(\R)$), repressing ($\Delta_p < 0$, strictly decreasing, such as a two-state chain $A \to B = 1 + u$, $B \to A = 1$ reading out state $A$, which gives $Y = 1/(2+u)$), and constitutive ($\Delta_p = 0$, constant). As functions of $u \ge 0$, the activating responses strictly contain multiplicative scaling ($a_p = c_p = 0$), additive basal-plus-enhancer scaling ($c_p = 0$), two-state telegraph bursting, equilibrium Shea--Ackers single-site recruitment, and the activating responses of arbitrary $S_p$-state driven promoter cycles with single-state input whose edges join distinct states (these are bounded in $u$, so $Y = u$ is not among them).
\item \emph{(Multi-state degree-$(m,m)$ bound.)} Suppose instead that enhancer $e$ linearly modulates outgoing edges from $m \ge 1$ distinct promoter states $\{u_1^*, \dots, u_m^*\} \subseteq V_p$, with strictly positive modulated edge rates $k_\ell(e, p) > 0$ ensuring a unique stationary distribution ($Z_p(e) > 0$). Then $Y_{ep} = P_{\mathrm{num},p}(u_e)/Q_{\mathrm{den},p}(u_e)$, where both $P_{\mathrm{num},p}$ and $Q_{\mathrm{den},p}$ have nonnegative coefficients and degree at most $m$ in $u_e$.
\end{enumerate}
\end{theorem1A}

\begin{proof}
By Kirchhoff's matrix-tree theorem~\cite{KingAltman1956,Estrada2016}, $\pi_s(e, p) = \rho_s(e, p)/Z_p(e)$ with $Z_p(e) = \sum_{s \in V_p} \rho_s(e, p) > 0$ and $\rho_s(e, p) = \allowbreak\sum_{T \in \Theta_s(G_p)} \prod_{\ell \in T} k_\ell(e, p)$, where $\Theta_s(G_p)$ is the set of directed spanning trees rooted at $s$. Each tree $T \in \Theta_s(G_p)$ has out-degree $0$ at $s$ and out-degree $1$ at every $w \neq s$.

For $s = u^*$, no tree in $\Theta_{u^*}(G_p)$ uses an edge leaving $u^*$, so $\rho_{u^*}(e, p) \equiv \rho_{u^*}^{(0)}(p) > 0$ is independent of $u_e$. For $s \neq u^*$, every tree in $\Theta_s(G_p)$ uses exactly one edge leaving $u^*$, making $\rho_s(e, p)$ affine in $u_e$ with nonnegative coefficients. The same holds for the flux sum: an initiation edge out of $u^*$ contributes $k_\ell(e,p)\rho_{u^*}^{(0)}(p)$, which is affine in $u_e$, and one out of $s \neq u^*$ contributes $k_{\ell'}(p)\rho_s(e,p)$, also affine in $u_e$. Summing gives $N_p(u_e) = \tilde a_p + \tilde b_p u_e$ and $Z_p(u_e) = D_{0,p} + D_{1,p} u_e$ with $D_{0,p} \ge \rho_{u^*}^{(0)}(p) > 0$. Dividing by $D_{0,p}$ gives~\eqref{eq:mobius_form}; differentiating gives $Y'_{ep}(u_e) = (b_p - a_p c_p)/(1 + c_p u_e)^2$, separating the three cases.

For part~(2), any spanning tree contains at most one outgoing edge from each $u_j^* \in \{u_1^*, \dots, u_m^*\}$. An initiation edge out of $u_j^*$ multiplies $\rho_{u_j^*}$, whose trees omit edges leaving $u_j^*$, so both numerator and denominator have degree at most $m$ in $u_e$.
\end{proof}

\begin{theorem1B}[Observable iff characterization of the activating subclass and $\RP^1$ physical realizability]\label{thm:1B}
Let $Y \in \R_{>0}^{E \times P}$ ($E \ge 4$, $P \ge 2$) be a positive activity matrix whose columns $\mathbf{Y}_{\cdot p}$ each take at least $4$ distinct values. For each promoter pair $(p, q)$, form the $E \times 4$ Hadamard-lifted matrix
\[
M_{pq} \;:=\; \bigl[\mathbf{1},\;\; \mathbf{Y}_{\cdot p},\;\; \mathbf{Y}_{\cdot q},\;\; \mathbf{Y}_{\cdot p} \odot \mathbf{Y}_{\cdot q}\bigr] \in \R^{E \times 4}.
\]
Then the following four statements are equivalent:
\begin{enumerate}
\item \emph{(Activating positive-coefficient King--Altman realization.)} There exist latent strengths $u_e \ge 0$ and strictly positive parameters $a_p, b_p, c_p > 0$ with $b_p - a_p c_p > 0$ such that $Y_{ep} = (a_p + b_p u_e)/(1 + c_p u_e)$ for all $(e, p)$.
\item \emph{(Pole-free $\PGL_2^+(\R)$ latent realization.)} There exist $u_e \in \R$ and maps $g_p \in \PGL_2^+(\R)$ without poles on $[\min_e u_e, \max_e u_e]$ such that $Y_{ep} = g_p(u_e)$ for all $(e, p)$.
\item \emph{(Hadamard rank-$3$ ideal and orientation.)} For each promoter pair $(p, q)$, we have $\rank(M_{pq}) = 3$, so $\ker(M_{pq})$ is spanned by a unique (up to scaling) null vector $(-\beta_{pq}, -\alpha_{pq}, \delta_{pq}, \gamma_{pq})^\top$ defining $g_{pq}(y) = (\alpha_{pq} y + \beta_{pq})/(\gamma_{pq} y + \delta_{pq})$ with $\det g_{pq} := \alpha_{pq}\delta_{pq} - \beta_{pq}\gamma_{pq} > 0$. In addition, $\gamma_{pq} Y_{ep} + \delta_{pq}$ stays nonzero with constant sign across all $e \in \Eset$, which means $\mathbf{Y}_{\cdot p}$ and $\mathbf{Y}_{\cdot q}$ are strictly comonotonic with matching tie classes. Under these two conditions, the \v{C}ech $1$-cocycle identity $g_{pr} = g_{qr} \circ g_{pq}$ holds automatically for every triple $(p, q, r)$.
\item \emph{(Comonotonic cross-ratio invariance.)} All columns of $Y$ are strictly comonotonic with matching tie classes, and for every promoter pair $(p, q)$ and every four enhancers taking distinct values in column $p$,
\[
\CR(Y_{e_1 p}, Y_{e_2 p};\, Y_{e_3 p}, Y_{e_4 p}) \;=\; \CR(Y_{e_1 q}, Y_{e_2 q};\, Y_{e_3 q}, Y_{e_4 q}).
\]
\end{enumerate}
When~(1)--(4) hold, $\mathbf{u}$ is identified up to the three-parameter group $\PGL_2^+(\R)$. The physical realizations ($u_e \ge 0$ and $a_p, b_p, c_p > 0$ for all $p$) contain a three-dimensional gauge family parameterized by $(\lambda, s, V_*)$, where $\lambda > 0$, $V_* \in (V_{\max}, V_{\mathrm{pole}}^+)$, and $0 \le s < s_{\max}(\lambda, V_*)$ (with $s_{\max}(\lambda, V_*) > 0$ keeping every pole negative and every intercept positive). Within this family, fixing the boundary gauge $\min_e u_e = 0$ ($s = 0$) leaves an open two-parameter family $(\lambda, V_*)$.
\end{theorem1B}

\begin{proof}
Clearly $(1) \Rightarrow (2)$ because $-1/c_p < 0 \le \min_e u_e$. For $(2) \Rightarrow (3)$, let $g_{pq} := g_q \circ g_p^{-1} \in \PGL_2^+(\R)$. Clearing its constant-sign denominator yields $(-\beta, -\alpha, \delta, \gamma)^\top \in \ker(M_{pq})$, so $\rank(M_{pq}) \le 3$. When $\gamma = 0$, $Y_{eq} = a Y_{ep} + b$ ($a > 0$), so the columns of $M_{pq}$ span $\{\mathbf{1}, \mathbf{Y}_{\cdot p}, \mathbf{Y}_{\cdot p}^2\}$ and have rank $3$ on three or more distinct entries by Vandermonde. Suppose $\gamma \neq 0$ and a second independent null vector exists. Eliminating $Y_{ep} Y_{eq}$ against $(-\beta, -\alpha, \delta, \gamma)^\top$ gives a nontrivial affine relation $c_0 + c_1 Y_{ep} + c_2 Y_{eq} = 0$. Substituting $Y_{eq} = (\alpha Y_{ep} + \beta)/(\gamma Y_{ep} + \delta)$ yields $(c_1\gamma) Y_{ep}^2 + (c_0\gamma + c_1\delta + c_2\alpha)Y_{ep} + (c_0\delta + c_2\beta) = 0$ at three or more distinct points. Every coefficient must vanish, forcing $c_1 = 0$ and hence $c_0 = c_2 = 0$ since $\det g_{pq} > 0$, a contradiction. Thus $\rank(M_{pq}) = 3$, and agreement at three distinct points gives $g_{qr} \circ g_{pq} = g_{pr}$ in $\PGL_2^+(\R)$.

Every pole-free map in $\PGL_2^+(\R)$ is strictly increasing and preserves cross-ratios, yielding $(3) \Rightarrow (4)$. Conversely, for $(4) \Rightarrow (3)$, three distinct enhancer values determine a unique $g_{pq} \in \PGL_2^+(\R)$; cross-ratio equality forces $Y_{eq} = g_{pq}(Y_{ep})$ for all $e$, and strict comonotonicity with matching tie classes keeps the pole outside $[\min_e Y_{ep}, \max_e Y_{ep}]$.

To show $(3) \Rightarrow (1)$ by $\RP^1$ pole relocation, pick a reference promoter $p_0$ and let $v_e := Y_{e,p_0} - \min_{e'} Y_{e',p_0} \in [0, V_{\max}]$. Each shifted map $h_p(v) := g_{p_0 p}(v + \min_{e'} Y_{e',p_0}) \in \PGL_2^+(\R)$ has its pole $v_p^*$ outside $[0, V_{\max}]$. Because $\Pset$ is finite, $V_{\mathrm{pole}}^+ := \min(\{v_p^* : v_p^* > V_{\max}\} \cup \{+\infty\}) > V_{\max}$. Given $V_* \in (V_{\max}, V_{\mathrm{pole}}^+)$, $\lambda > 0$, and $s \ge 0$, set
\[
u_e \;=\; \psi_{\lambda,s,V_*}(v_e) \;:=\; \lambda\,\frac{v_e}{1 - v_e/V_*} + s \;\ge\; 0.
\]
Here $\psi_{\lambda,s,V_*}$ maps $[0, V_{\max}]$ bijectively onto $[s, U_{\max}] \subset [0, \infty)$ and moves every pole $v_p^*$ strictly below $s$: $v_p^* < 0$ makes $1 - v_p^*/V_* > 1$, $v_p^* = \infty$ maps to $s - \lambda V_* < s$, and $v_p^* > V_*$ makes $1 - v_p^*/V_* < 0$ with $v_p^* > 0$. Taking $s = 0$ yields $(1)$ directly: every pole $u_p^* = \psi_{\lambda,0,V_*}(v_p^*)$ is negative ($c_p = -1/u_p^* > 0$), $a_p = h_p(0) = \min_e Y_{ep} > 0$, and $b_p > a_p c_p > 0$.

More generally, write $v_p^{(0)} \in \RP^1$ for the unique zero of $h_p$. Since $h_p(0) > 0$, its image $u_p^{(0)} = \psi_{\lambda,0,V_*}(v_p^{(0)})$ is nonzero. Choosing
\[
0 \le s < s_{\max}(\lambda, V_*) \;:=\; \min_{p \in \Pset} \min\Bigl(\bigl|\psi_{\lambda,0,V_*}(v_p^*)\bigr|,\; \bigl\{\bigl|\psi_{\lambda,0,V_*}(v_p^{(0)})\bigr| : \psi_{\lambda,0,V_*}(v_p^{(0)}) < 0\bigr\}\Bigr) > 0
\]
keeps $0$ strictly above every shifted pole and every negative shifted zero, so $c_p > 0$, $a_p = h_p(\psi_{\lambda,s,V_*}^{-1}(0)) > 0$, and $b_p > a_p c_p > 0$ for all $p$. Normalizing $\min_e u_e = 0$ sets $s = 0$, leaving the open two-parameter gauge $(\lambda, V_*) \in (0, \infty) \times (V_{\max}, V_{\mathrm{pole}}^+)$.
\end{proof}

\section{Strict Four-Tier Mechanistic Hierarchy and Multi-Step Separation}\label{sec:hierarchy}

Restrict to the space $\Yfour \subset \R_{>0}^{E \times P}$ ($E, P \ge 4$) of positive activity matrices whose columns each take at least $4$ distinct values. We define four nested classes of activating cis-regulatory matrices:
\begin{itemize}
\item \textbf{Tier~1 ($\Ttier_1$, multiplicative / rank-$1$):} $Y_{ep} = u_e v_p$ ($u_e, v_p > 0$), characterized by vanishing $2 \times 2$ minors.
\item \textbf{Tier~2 ($\Ttier_2$, activating single-step King--Altman / $\PGL_2^+$):} $Y_{ep} = (a_p + b_p u_e)/(1 + c_p u_e)$ ($u_e \ge 0$, $a_p, b_p, c_p \ge 0$, $b_p - a_p c_p > 0$), characterized by Theorem~1B.
\item \textbf{Tier~2B ($\Ttier_{2\mathrm{B}}$, strictly increasing 1D multi-step / cooperative kinetics):} $Y_{ep} = f_p(u_e)$ for arbitrary strictly increasing functions $f_p \colon \R \to \R_{>0}$, characterized by strict comonotonicity with identical tie classes: $Y_{e_1 p} > Y_{e_2 p} \iff Y_{e_1 q} > Y_{e_2 q}$ for all $e_1, e_2, p, q$. (Allowing weakly non-decreasing $f_p$ relaxes this to absence of strict $2 \times 2$ reversals, $(Y_{e_1 p} - Y_{e_2 p})(Y_{e_1 q} - Y_{e_2 q}) \ge 0$.)
\item \textbf{Tier~3 ($\Ttier_3$, non-1D-activating compatibility):} $\Yfour \setminus \Ttier_{2\mathrm{B}}$, where any strict $2 \times 2$ rank reversal ($Y_{e_1 p} > Y_{e_2 p}$ and $Y_{e_1 q} < Y_{e_2 q}$) falsifies every activating one-dimensional model in $\Ttier_{2\mathrm{B}}$ (and every weakly non-decreasing 1D model).
\end{itemize}

\begin{remark}[Activating swaps versus signed cofactor dimension]\label{rem:swaps_vs_signed}
A single $2 \times 2$ rank reversal certifies $r^* \ge 2$ only within all-activating models, because a single-channel repressing promoter ($\Delta_q < 0$ in Theorem~1A, or $w_q < 0$ in Model~A below) also reverses enhancer order. Certifying $r^* \ge 2$ when arbitrary repression is permitted requires the $3 \times 2$ Radon witness of Theorem~3A.
\end{remark}

\begin{theorem2}[Strict four-tier inclusion chain and canonical three-state Pol~II witness]\label{thm:2}
On $\Yfour$ ($E, P \ge 4$), $\Ttier_1 \subsetneq \Ttier_2 \subsetneq \Ttier_{2\mathrm{B}} \subsetneq \Yfour$. Take the three-state Pol~II transcription cycle (unbound $S_0 \xrightarrow{k_{\mathrm{on}}}$ paused $S_1 \xrightarrow{k_{\mathrm{rel}}}$ elongating $S_2 \xrightarrow{k_{\mathrm{term}}} S_0$, with unbinding $S_1 \xrightarrow{k_{\mathrm{off}}} S_0$; all rate constants below are nonnegative, $k_{\mathrm{term}} > 0$, and $k_{\mathrm{on}} > 0$ or $k_{\mathrm{off}} + k_{\mathrm{rel}} > 0$). Let enhancer $e$ linearly accelerate both recruitment ($k_{\mathrm{on}} = \alpha_{0,p} + \alpha_{1,p} u_e$) and pause-release ($k_{\mathrm{rel}} = \beta_{0,p} + \beta_{1,p} u_e$). Its exact King--Altman steady-state flux is
\[
Y_{ep} \;=\; \frac{k_{\mathrm{term}}\,k_{\mathrm{on}}(u_e)\,k_{\mathrm{rel}}(u_e)}{k_{\mathrm{term}}\bigl(k_{\mathrm{off}} + k_{\mathrm{rel}}(u_e)\bigr) + k_{\mathrm{on}}(u_e)\bigl(k_{\mathrm{term}} + k_{\mathrm{rel}}(u_e)\bigr)}.
\]
Pair a recruitment-only promoter $p$ ($\beta_{1,p} = 0$, $\alpha_{1,p} > 0$, and $k_{\mathrm{rel},p} = \beta_{0,p} > 0$, so that column $p$ is nonzero) with a dual-step promoter $q$ ($\alpha_{1,q}, \beta_{1,q} > 0$, $k_{\mathrm{off}} > 0$) that obeys the non-cancellation conditions $k_{\mathrm{off}} + k_{\mathrm{rel}}(-\alpha_{0,q}/\alpha_{1,q}) \neq 0$ and $k_{\mathrm{off}} + k_{\mathrm{on}}(-\beta_{0,q}/\beta_{1,q}) \neq 0$ (both automatic when $\alpha_{0,q} = \beta_{0,q} = 0$), and let every remaining column of $Y$ be positive and respond strictly increasingly in $u_e$ (for instance, further promoters of the same cycle with $\alpha_{1} > 0$ and $k_{\mathrm{rel}} > 0$ on $u_e > 0$). Then for any $E \ge 4$ distinct strengths $0 < u_1 < \dots < u_E$, the matrix satisfies $Y \in \Ttier_{2\mathrm{B}}$ (no rank reversals and matching tie classes), yet $\rank(M_{pq}) = 4$ and $Y \notin \Ttier_2$.
\end{theorem2}

\begin{proof}
The inclusions are immediate. The first is strict because $Y_{ep} = p + u_e$ with $p = 1, \dots, P$ and distinct $u_e > 0$ lies in $\Ttier_2$ and has rank $2$. The last is strict because any matrix in $\Yfour$ with one strictly increasing and one strictly decreasing column has a rank reversal. The rest of the proof shows that the middle inclusion is strict. From the spanning-tree weights $\rho_0 = k_{\mathrm{term}}(k_{\mathrm{off}} + k_{\mathrm{rel}})$, $\rho_1 = k_{\mathrm{on}} k_{\mathrm{term}}$, and $\rho_2 = k_{\mathrm{on}} k_{\mathrm{rel}}$, we get
\[
Y_{ep}^{-1} \;=\; k_{\mathrm{term}}^{-1} + k_{\mathrm{rel}}(u_e)^{-1} + k_{\mathrm{on}}(u_e)^{-1}\!\left(1 + \frac{k_{\mathrm{off}}}{k_{\mathrm{rel}}(u_e)}\right).
\]
This reciprocal decreases strictly on $u_e > 0$ whenever $\alpha_1 > 0$ and $k_{\mathrm{rel}} > 0$ there, so columns $p$ and $q$ increase strictly in $u_e$; the remaining columns do so by hypothesis, and $Y \in \Ttier_{2\mathrm{B}}$.

By the non-cancellation conditions, $Y_{eq}(u) = P_{\mathrm{num}}(u)/Q_{\mathrm{den}}(u)$ is reduced with $\deg P_{\mathrm{num}} = \deg Q_{\mathrm{den}} = 2$ and $\gcd(P_{\mathrm{num}}, Q_{\mathrm{den}}) = 1$. Writing $x := Y_{ep}$ and substituting the invertible M\"obius map $u = g_p^{-1}(x)$ preserves coprimality and degree, yielding $Y_{eq} = \tilde P(x)/\tilde Q(x)$ with $\gcd(\tilde P, \tilde Q) = 1$ and $\max(\deg \tilde P, \deg \tilde Q) = 2$ (even if the pole $u_p^* < 0$ of $g_p$ cancels a root of $Q_{\mathrm{den}}$, leaving $\deg \tilde Q \le 1$ and $\deg \tilde P = 2$). Any nontrivial bilinear equation $(\gamma x + \delta)Y_{eq} - (\alpha x + \beta) = 0$ becomes $(\gamma x + \delta)\tilde P(x) - (\alpha x + \beta)\tilde Q(x) = 0$. It cannot vanish identically, since coprimality would force $\tilde Q \mid (\gamma x + \delta)$ and $\tilde P \mid (\alpha x + \beta)$ with at least one linear factor nonzero, contradicting $\max(\deg \tilde P, \deg \tilde Q) = 2 > 1$. Being of degree at most $3$, it vanishes at most $3$ times in $x$, so $\rank(M_{pq}) = 4$ for every $E \ge 4$.
\end{proof}

\section{Quasilinear Radon-Bipartition Bounds and Minimax Inference}\label{sec:radon}

We next lower-bound the cofactor dimension $r^*$ without assuming linearity, continuity, or activation-only promoters. A matrix $Y$ belongs to the \emph{quasilinear $r$-cofactor class} if $Y_{ep} = F_p(\mathbf{u}_e)$ for vectors $\mathbf{u}_e \in \R^r$ and maps $F_p \colon \conv\{\mathbf{u}_e\} \to \R$ whose strict superlevel sets $\{F_p > t\}$ and strict sublevel sets $\{F_p < t\}$ are convex for every $t \in \R$. This class contains both:
\begin{itemize}
\item \textbf{Model~A (monotone $r$-cofactor linear-index):} $Y_{ep} = f_p(\mathbf{w}_p^\top \mathbf{u}_e)$ for arbitrary strictly increasing $f_p \colon \R \to \R_{>0}$ (not necessarily continuous) and signed weights $\mathbf{w}_p \in \R^r$;
\item \textbf{Model~B ($r$-cofactor rational King--Altman):} $Y_{ep} = (a_p + \mathbf{b}_p^\top \mathbf{u}_e)/(1 + \mathbf{c}_p^\top \mathbf{u}_e)$ with $1 + \mathbf{c}_p^\top \mathbf{u}_e > 0$ on $\conv\{\mathbf{u}_e\}$, allowing $\mathbf{c}_p$ and $\mathbf{b}_p$ to point in different directions.
\end{itemize}

\begin{theorem3A}[Quasilinear Radon-Bipartition cofactor-dimension lower bound]\label{thm:3A}
Fix an integer $d \ge 2$, and suppose a set $\Eset_0 = \{e_1, \dots, e_{d+1}\} \subseteq \Eset$ of $d+1$ enhancers has the property that for every non-trivial unordered bipartition $\{A, B\}$ of $\Eset_0$ ($A \cup B = \Eset_0$, $A \cap B = \emptyset$, $A, B \neq \emptyset$; $N_{\mathrm{bip}} := 2^d - 1$ cuts in total), some promoter $p = p(A, B) \in \Pset$ strictly separates $A$ from $B$:
\[
\min_{a \in A} Y_{ap} > \max_{b \in B} Y_{bp} \qquad \text{or} \qquad \min_{b \in B} Y_{bp} > \max_{a \in A} Y_{ap}.
\]
Then no quasilinear $r$-cofactor model (in particular neither Model~A nor Model~B) with $r \le d - 1$ realizes $Y$; hence $r^*(Y) \ge d$ in the quasilinear class.
\end{theorem3A}

\begin{proof}
Suppose to the contrary that $Y_{ep} = F_p(\mathbf{u}_e)$ with $\mathbf{u}_1, \dots, \mathbf{u}_{d+1} \in \R^r$ and $r \le d - 1$. By Radon's theorem~\cite{Radon1921}, some non-trivial bipartition $\{A^*, B^*\}$ of $\Eset_0$ admits a point $\mathbf{u}^* \in \conv\{\mathbf{u}_a : a \in A^*\} \cap \conv\{\mathbf{u}_b : b \in B^*\}$. Let $p = p(A^*, B^*)$ and assume without loss of generality that $\min_{a \in A^*} Y_{ap} > t > \max_{b \in B^*} Y_{bp}$. Convexity of $\{F_p > t\}$ forces $F_p(\mathbf{u}^*) > t$, while convexity of $\{F_p < t\}$ forces $F_p(\mathbf{u}^*) < t$, impossible. Under discontinuous Model~A, strict monotonicity of $f_p$ separates the linear forms directly ($\min_{A^*} \mathbf{w}_p^\top \mathbf{u}_a > s > \max_{B^*} \mathbf{w}_p^\top \mathbf{u}_b$), forcing both $\mathbf{w}_p^\top \mathbf{u}^* > s$ and $\mathbf{w}_p^\top \mathbf{u}^* < s$; under Model~B, multiplying by $1 + \mathbf{c}_p^\top \mathbf{u}_e > 0$ gives disjoint half-spaces $\{(\mathbf{b}_p - t\mathbf{c}_p)^\top \mathbf{u} + (a_p - t) \gtrless 0\}$.
\end{proof}

\begin{remark}[Witness compactness bounds]\label{rem:compactness}
At most $2^d - 1$ promoters are needed for a Radon witness. Because any strict ordering of $d+1$ enhancers separates at most $2$ bipartitions of size $k \mid (d + 1 - k)$ when $k < (d+1)/2$, and at most $1$ when $2k = d + 1$, the minimum promoter count satisfies
\[
P_{\min}(d) \;\ge\; \max\!\left(\left\lceil\frac{2^d - 1}{d}\right\rceil,\; \max_{1 \le k \le \lfloor (d+1)/2 \rfloor} \left\lceil\frac{c_k}{\eta_k}\right\rceil\right),
\]
with $c_k = \binom{d+1}{k}$ (halved when $2k = d+1$) and $\eta_k = 2$ for $2k < d+1$, $\eta_k = 1$ otherwise. The minimal witness dimensions are $3 \times 2$ for $r^* \ge 2$ (repression-immune), $4 \times 3$ for $r^* \ge 3$, and $5 \times 5$ for $r^* \ge 4$ (at $d=4$, the $\binom{5}{2} = 10$ cuts of size $2 \mid 3$ need at least $10/2 = 5$ promoters, attained by partitioning $K_5$ into five $2$-edge matchings).
\end{remark}

\begin{theorem3B}[Global spectral Forster sign-rank lower bound]\label{thm:3B}
For any promoter threshold vector $\mathbf{t} \in \R^P$ and any $m \times n$ submatrix ($m, n \ge 1$) with $Y_{ep} \neq t_p$, the sign matrix $S_{ep}(\mathbf{t}) := \sgn(Y_{ep} - t_p) \in \{-1, +1\}^{m \times n}$ has $\signrank(S(\mathbf{t})) \le r + 1$ whenever $Y$ belongs to the quasilinear $r$-cofactor class, in particular under Model~A and Model~B: in each column the convex hulls of $\{\mathbf{u}_e : Y_{ep} > t_p\}$ and $\{\mathbf{u}_e : Y_{ep} < t_p\}$ are disjoint, so an affine function of $\mathbf{u}_e$ separates them. By Forster's theorem~\cite{Forster2002}, $r^*(Y) \ge \lceil \sqrt{mn}/\|S(\mathbf{t})\|_{\mathrm{op}} \rceil - 1$ in the quasilinear class.
\end{theorem3B}

\begin{theorem4A}[Gaussian symmetric projective profile-likelihood test for $\Ttier_2$]\label{thm:4A}
Assume independent Gaussian log-activity measurements $\hat L_{ep} = \log Y_{ep} + \varepsilon_{ep}$ with $\varepsilon_{ep} \sim \Ndist(0, \sigma_{ep}^2)$ (or standardized errors $\varepsilon_{ep}/\sigma_{ep} \xrightarrow{d} \Ndist(0, 1)$ independently) and known positive variances $\sigma_{ep}^2 = \tau^2 v_{ep}$ (fixed $v_{ep} > 0$, noise scale $\tau \to 0$). Let $\mathcal{A}_{\mathrm{adm}}$ denote the set of admissible pairs $(g, \mathbf{y})$ with $\mathbf{y} \in \R_{>0}^E$ and $g \in \PGL_2^+(\R)$ pole-free on $[\min_e y_e, \max_e y_e]$ with $g(y_e) > 0$ for every $e \in \Eset$, and write $g_\theta$ for $g$ in a local chart $\theta \in \R^3$ of $\PGL_2^+(\R)$. The set $\mathcal{A}_{\mathrm{adm}}$ is invariant under the joint involution $(g, \mathbf{y}) \mapsto (g^{-1}, g(\mathbf{y}))$ with $g(\mathbf{y}) := (g(y_e))_{e \in \Eset}$, whereas inverting $g$ at a fixed $\mathbf{y}$ need not preserve admissibility. For any pair of distinct promoters $p \neq q$ satisfying $Y_{eq} = g_{\theta_0}(Y_{ep})$ with $\mathbf{y}_0 := (Y_{ep})_{e \in \Eset}$ (at least $4$ distinct values, $(g_{\theta_0}, \mathbf{y}_0) \in \mathcal{A}_{\mathrm{adm}}$; the Jacobian of $\theta \mapsto \log g_\theta(\mathbf{y}_0)$ at $\theta_0$ then has full rank, because three distinct values already determine $g_\theta$ to first order), the exact symmetric projective profile-likelihood statistic
\[
\QPGL(p, q) \;:=\; \inf_{(g, \mathbf{y}) \in \mathcal{A}_{\mathrm{adm}}} \sum_{e=1}^E \left[\frac{(\hat L_{ep} - \log y_e)^2}{\sigma_{ep}^2} + \frac{(\hat L_{eq} - \log g(y_e))^2}{\sigma_{eq}^2}\right]
\]
satisfies $\QPGL(p, q) = \QPGL(q, p)$ and converges in distribution to $\chi^2_{E-3}$ as $\tau \to 0$.
\end{theorem4A}

\begin{proof}
Symmetry holds because the involution $(g, \mathbf{y}) \mapsto (g^{-1}, g(\mathbf{y}))$ maps $\mathcal{A}_{\mathrm{adm}}$ onto itself and exchanges the two sums term by term. The infimum cannot be replaced by a minimum: for every $\tau > 0$, already at $E = 4$, there are open sets of observations, hence events of positive probability, on which no admissible pair attains it.

Put $\boldsymbol{\eta} := (\log y_1, \dots, \log y_E, \theta) \in \R^{E+3}$ and define the whitened residual map
\[
\mathbf{r}(\boldsymbol{\eta}) \;:=\; \bigl(\sigma_{ep}^{-1}(\log y_e - \hat L_{ep}),\; \sigma_{eq}^{-1}(\log g_\theta(y_e) - \hat L_{eq})\bigr)_{e=1}^E \in \R^{2E}.
\]
Evaluating the objective at the true pair $(g_{\theta_0}, \mathbf{y}_0)$ gives $\QPGL(p, q) \le \sum_e (\varepsilon_{ep}^2/\sigma_{ep}^2 + \varepsilon_{eq}^2/\sigma_{eq}^2) = O_p(1)$, so every near-minimizing pair (with objective at most $\QPGL(p, q) + 1$) has each fitted log pair $(\log y_e, \log g(y_e))$ within $O_p(\tau)$ of the true pair $(\log Y_{ep}, \log Y_{eq})$. Since at least $4$ of these true pairs are distinct and three distinct pairs determine a M\"obius map uniquely and smoothly, such fits satisfy $\|\boldsymbol{\eta} - \boldsymbol{\eta}_0\| = O_p(\tau)$ in the regular chart $\theta$; with probability tending to one the infimum is therefore approached only in a shrinking neighborhood of $\boldsymbol{\eta}_0$ in the interior of $\mathcal{A}_{\mathrm{adm}}$. Because $\log g_\theta(e^{\ell})$ is smooth near the true interior parameter $\boldsymbol{\eta}_0$ and its Jacobian $J_0 \in \R^{2E \times (E+3)}$ has full column rank $E+3$, a second-order expansion as $\tau \to 0$ gives $\QPGL(p, q) = \|(I_{2E} - P_{J_0})\mathbf{Z}\|_2^2 + o_p(1)$, where $\mathbf{Z} \sim \Ndist(\mathbf{0}, I_{2E})$ and $P_{J_0}$ is the orthogonal projector onto the $(E+3)$-dimensional column space of $J_0$. Hence $\QPGL(p, q) \xrightarrow{d} \chi^2_{2E - (E+3)} = \chi^2_{E-3}$.
\end{proof}

Numerically, parameterizing $g_\theta(y) = a + d y / (1 + c y)$ ($d > 0$, $1 + c y > 0$), we fit $\QPGL(p, q)$ by scanning a $33$-point signed-$c$ grid, updating $\log y_e$ with vectorized Gauss--Newton steps, and polishing $(a, \log d, c)$ via Nelder--Mead; write $\hat Q_{\mathrm{PGL}_2}(p \to q)$ for this directional fit. Taking the smaller of the two directions avoids pole-boundary local optima and restores symmetry in $(p, q)$:
\begin{equation}\label{eq:tpgl2}
\TPGL(p, q) \;:=\; \min\bigl(\hat Q_{\mathrm{PGL}_2}(p \to q),\; \hat Q_{\mathrm{PGL}_2}(q \to p)\bigr), \qquad
\ZPGL(p, q) \;:=\; \frac{\TPGL(p, q) - (E - 3)}{\sqrt{2(E - 3)}}.
\end{equation}
The minimum of two local fits can still miss the global optimum at finite noise, so Appendix~\ref{app:controls} checks the empirical null behavior of $\TPGL$ across five matched-noise synthetic controls. Even under a $20\times$ saturation spread, $\TPGL$ triggers $0/120$ rejections in the primary run and $0/150$ in independent replication at $Z > 5$.

\begin{theorem4B}[Matching minimax detection rates for swap and Radon $r^* \ge d$ certification]\label{thm:4B}
Suppose log-activity measurements have independent Gaussian noise $\Ndist(0, \sigma^2/B)$ across $B$ independent plasmid barcodes per $(e, p)$ pair:
\begin{enumerate}
\item On a fixed quadruple $(e_1, e_2, p, q)$ with log-margin $\delta$, testing an activating-1D swap at error $\alpha \in (0, 1/4)$ has minimax threshold $\Theta(\sigma\sqrt{\log(1/\alpha)/B})$. For a swap at an unknown place of an $E \times P$ matrix ($E, P \ge 2$) the threshold is $\Theta(\sigma\sqrt{(\log(1/\alpha) + \log(EP))/B})$. Here a possibly randomized test has error $\alpha$ if both of its worst-case error probabilities are at most $\alpha$, the threshold is the infimum of the margins for which such a test exists, and the null consists of the activating one-dimensional models.
\item Fix a candidate $(d+1) \times N_{\mathrm{bip}}$ submatrix ($N_{\mathrm{bip}} := 2^d - 1$, $d \ge 2$) whose promoter assignments and orientations for the $N_{\mathrm{bip}}$ bipartitions $\{A_k, B_k\}$ of $\Eset_0 = \{1, \dots, d+1\}$ are pre-selected (for instance, on an independent training split), with distinct promoters for distinct bipartitions. Margins are differences of log-activities. Testing $\Hnull(\text{Model~A}, r \le d - 1)$ against $\Halt(r^* \ge d,\; \text{worst-case bipartition margin} \ge \delta_d)$ at error $\alpha \in (0, 1/4)$ has matching minimax rate
\[
\delta_d^* \;=\; \Theta\!\left(\sigma\sqrt{\frac{d + \log(1/\alpha)}{B}}\right).
\]
\end{enumerate}
\end{theorem4B}

\begin{proof}
Part~(1) on a fixed quadruple is standard two-point Gaussian separation. For the search, reject when some quadruple shows both observed gaps above $\delta/2$. If all $EP$ errors are below $\delta/4$ in absolute value, which has probability at least $1 - \alpha$ once $\delta \ge C\sigma\sqrt{(\log(1/\alpha) + \log(EP))/B}$, this decision is right under both hypotheses. For the lower bound, the zero log-table is a limit of activating one-dimensional tables. Compare it with the uniform mixture of the $n := \lfloor E/2 \rfloor \lfloor P/2 \rfloor \ge EP/9$ tables that carry a swap $\pm\delta/2$ in one of $n$ disjoint $2 \times 2$ blocks: its $\chi^2$-divergence is $(\exp(B\delta^2/\sigma^2) - 1)/n \le 1$ for $\delta \le \sigma\sqrt{\log(1 + n)/B}$, so no test has both errors below $1/4$ there, and the fixed quadruple adds the term $\log(1/\alpha)$. For the upper bound in~(2), Radon's theorem implies that every null in $\Hnull$ fails to separate some cut $k^*$, leaving a pair $(a^*, b^*) \in A_{k^*} \times B_{k^*}$ with true gap $L_{a^*, p_{k^*}} - L_{b^*, p_{k^*}} \le 0$ and noise difference $\varepsilon_{a^*, p_{k^*}} - \varepsilon_{b^*, p_{k^*}} \sim \Ndist(0, 2\sigma^2/B)$. Rejecting when $\min_k(\min_{a \in A_k} \hat L_{a, p_k} - \max_{b \in B_k} \hat L_{b, p_k}) > \tau$ bounds Type-I error by $\alpha$ at $\tau = \sqrt{2}\,\sigma\,\Phi^{-1}(1-\alpha)/\sqrt{B}$ (conservatively $2\sigma\sqrt{\log(1/\alpha)/B}$), without any union bound over cuts. Under $\Halt$, a union bound over at most $N_{\mathrm{bip}}(d+1)^2/4$ pairs gives power at least $1 - \alpha$ once $\delta_d \ge C\sigma\sqrt{(d + \log(1/\alpha))/B}$.

For the matching lower bound, use Gale duality and an Ingster--Suslina $\chi^2$ bound. Define $P_0 \in \Halt$ by setting $L^{(0)}_{a, p_k} = +\delta_d/2$ for $a \in A_k$ and $-\delta_d/2$ for $b \in B_k$. For each $k \in \{1, \dots, N_{\mathrm{bip}}\}$, pick a nonzero vector $\mathbf{v}^{(k)} \in \R^{d+1}$ with $\sum_i v_i^{(k)} = 0$, $v_a^{(k)} > 0$ on $A_k$, and $v_b^{(k)} < 0$ on $B_k$, and let $U^{(k)} \in \R^{(d+1)\times(d-1)}$ have columns forming a basis of $\operatorname{span}(\mathbf{1}, \mathbf{v}^{(k)})^\perp \subset \R^{d+1}$. The rows $\mathbf{u}_1^{(k)}, \dots, \mathbf{u}_{d+1}^{(k)} \in \R^{d-1}$ sit in general position with $\{A_k, B_k\}$ as their sole Radon partition. Every other cut $j \neq k$ is strictly linearly separable in $\R^{d-1}$, so a steep sigmoid $f_j^{(M_0)}(z) = \frac{\delta_d}{2}\tanh(M_0(z - s_j))$ approximates column $p_j$ of $P_0$ arbitrarily closely as $M_0 \to \infty$.

In column $p_k$, because $d + 1 \ge 3$, one side of $\{A_k, B_k\}$ has at least two points; assume $|A_k| \ge 2$ and pick $a^* \in A_k$, whose Radon weight obeys $0 < \lambda_{a^*} < 1$. The remaining $d$ points $\{\mathbf{u}_e^{(k)} : e \neq a^*\}$ are affinely independent in $\R^{d-1}$, so an affine map $\ell(\mathbf{u}) = \mathbf{w}_k^\top \mathbf{u} + c_k$ equals $+\delta_d/2$ on $A_k \setminus \{a^*\}$ and $-\delta_d/2$ on $B_k$. Plugging this into the Radon identity $\sum_{A_k} \lambda_a \ell(\mathbf{u}_a^{(k)}) = \sum_{B_k} \mu_b \ell(\mathbf{u}_b^{(k)}) = -\delta_d/2$ yields
\[
\ell\bigl(\mathbf{u}_{a^*}^{(k)}\bigr) \;=\; -\frac{2 - \lambda_{a^*}}{2\lambda_{a^*}}\,\delta_d \;<\; -\frac{\delta_d}{2},
\]
strictly since $\lambda_{a^*} < 1$. Applying $f_k^{(M_0)}(z) = \frac{\delta_d}{2}\tanh(M_0 z)$ gives nulls $Q_k^{(M_0)} \in \Hnull(r \le d - 1)$ whose TV limit $Q_k$ as $M_0 \to \infty$ differs from $P_0$ only at entry $(a^*, p_k)$, by $\delta_d$. Because the $Q_k$ modify disjoint columns, their mixture $\bar Q = N_{\mathrm{bip}}^{-1}\sum_{k=1}^{N_{\mathrm{bip}}} Q_k$ obeys
\[
\chi^2(\bar Q \,\|\, P_0) \;=\; \frac{1}{N_{\mathrm{bip}}^2}\sum_{k=1}^{N_{\mathrm{bip}}} \chi^2(Q_k \,\|\, P_0) \;=\; \frac{\exp(B\delta_d^2/\sigma^2) - 1}{2^d - 1} \;\le\; 1
\]
whenever $\delta_d \le \sigma\sqrt{(d \log 2)/B}$. Sending $M_0 \to \infty$ in Le~Cam's inequality and combining with the single-column bound $\Omega(\sigma\sqrt{\log(1/\alpha)/B})$ completes the proof.
\end{proof}

\section{Mammalian Experimental Atlas and Barcode Pseudo-Replication Audit}\label{sec:atlas}

\subsection{Technical-replicate versus disjoint plasmid-barcode variance (\texorpdfstring{\texttt{GSE184426}}{GSE184426})}\label{subsec:barcode}

Following barcode-level MPRA practice~\cite{Myint2019}, we take plasmid barcodes rather than technical RNA replicates as the sampling unit in human K562 ExP STARR-seq (\texttt{GSE184426}~\cite{Bergman2022}). Estimator details (disjoint $50/50$ hash-split sandwich SEs, Empirical Bayes moderation, and leak-free mouse replicate SEs) appear in Appendix~\ref{app:methods}. Splitting shared-barcode technical RNA replicates instead of disjoint $50/50$ plasmid barcodes (calibration $\MAD(z_{\mathrm{cal}}) = 1.054$--$1.113$, Figure~\ref{fig:barcode_radon}(a)) severely understates noise:
\begin{itemize}
\item In \texttt{GSE184426\_100x100} ($524{,}568$ non-scramble barcodes, median $21$--$23$ per half), technical RNA-replicate half-split SD is $0.057$ and disjoint-\texttt{eDNA} SD is $0.071$. Disjoint-barcode half-split SD is $0.203$: $3.6\times$ larger ($2.5\times$ full-pool SE understatement after dividing by $\sqrt{2}$ to scale from half-pool to full pool; independent replication gives $0.174$, $3.1\times$ half-split / $2.2\times$ full-pool).
\item In \texttt{GSE184426\_1Kx1K} ($5.03$ million non-scramble barcodes, $388{,}307$ pairs with $\mathrm{DNA} \ge 80$ and $n_{\mathrm{bc}} \ge 4$; dense $131 \times 132$ native core, median $14$ per half), technical RNA-replicate SD is $0.041$, while disjoint-barcode half-split SD is $0.397$: $9.7\times$ larger ($6.9\times$ full-pool SE understatement after $\sqrt{2}$ scaling; independent replication gives $0.351$, $8.6\times$ / $6.1\times$).
\end{itemize}

Disjoint plasmid-barcode halves remove shared barcode-sequence artifacts, though not library-level or cell-line episomal assay effects. For equal-variance independent noisy halves $L_A = \mu + \varepsilon_A$ and $L_B = \mu + \varepsilon_B$, the denoised oracle $R^2$ ceiling against noisy $L_B$ equals $\corr(L_A, L_B) = \Var(\mu)/(\Var(\mu) + \Var(\varepsilon))$; for unequal-variance splits such as mouse $\texttt{br1+br2} \to \texttt{br3}$ (where $\Var(\varepsilon_A) \approx \frac{1}{2}\Var(\varepsilon_B)$), $\corr(L_A, L_B)$ is a slightly generous upper bound on $\Var(\mu)/(\Var(\mu) + \Var(\varepsilon_B))$.

\begin{figure}[!tbp]
\centering
\includegraphics[width=\textwidth]{figs/fig2_barcode_and_radon.pdf}
\caption{Barcode variance inflation and native mammalian $r^* \ge 3$ certification. \textbf{(a)}~Shared-barcode technical RNA splits understate disjoint plasmid-barcode half-split SD by $3.1\times$--$9.7\times$ ($2.2\times$--$6.9\times$ full-pool SE) in human K562 \texttt{GSE184426}; open diamonds mark independent replications. \textbf{(b)}~Held-out biological replicate \texttt{br3} log-activities ($\pm$ leak-free Empirical-Bayes SE) for the native $4 \times 6$ mouse ESC \emph{Tfcp2l1} witness (\texttt{GSE186265}). \textbf{(c)}~All $7/7$ bipartitions separate on held-out \texttt{br3} ($4.05\times$--$63.45\times$, $\min Z = 4.77$), with all $21/21$ individual-replicate cuts positive, excluding every $r \le 2$ quasilinear model.}
\label{fig:barcode_radon}
\end{figure}

\subsection{Four-tier variance decomposition and human \texorpdfstring{\texttt{100x100} / \texttt{1Kx1K}}{100x100 / 1Kx1K} audit}\label{subsec:human}

Table~\ref{tab:atlas} gives the held-out variance decompositions across all four kinetic tiers along with bidirectional $\TPGL$ and activating-1D swap counts. On native human \texttt{1Kx1K} with disjoint plasmid barcodes, one-dimensional models account for about one-fifth of the $0.0245$ reproducible non-multiplicative gap (Tier~2 $+19.6\%$, Tier~2B $+21.2\%$), while bilinear Rank-2 ($+40.1\%$, $1.9\times$ Tier~2B) and Rank-3 ($+60.0\%$, $2.8\times$ Tier~2B) capture most of the remainder. At $B \approx 14$ barcodes per half, single-pair noise ($\mathrm{SD} = 0.397$) lies near the Theorem~4B(2) minimax floor for individual $4 \times 6$ human submatrices. On \texttt{100x100} (which includes Bergman et al.'s synthetic motif-multimer enhancers \texttt{fosjunx4}, \texttt{gabpax6} and \texttt{+GABPA} promoters), Theorem~3A certifies $r^* \ge 2$ in the signed quasilinear class on disjoint plasmid barcodes via the $3 \times 3$ submatrix in Table~\ref{tab:human_radon} ($\min Z_{\mathrm{test}} = 7.60$). Across $10/10$ random $50/50$ reshuffles of the barcode pool, all $10$ splits cleared $Z > 3$ ($\min Z_{\mathrm{test}} \in [4.65, 5.66]$, median $5.01$, fold-gap at least $3.14\times$).

\begin{table}[!tbp]
\centering
\caption{Held-out four-tier variance decomposition and hypothesis tests across human K562 (\texttt{GSE184426}) and mouse ESC SuRE (\texttt{GSE186265}) screens.}
\label{tab:atlas}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3.5pt}
{\scriptsize
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
\textbf{Matrix (Split)} & $E \times P$ & \textbf{Ceil.} & \textbf{T1} & \textbf{T2} & \textbf{T2B} & \textbf{R2} & \textbf{R3} & $\TPGL$ ($Z>5$) & \textbf{Swaps} ($Z>3/5$) \\
\midrule
Human \texttt{100x100} Nat.\ (\texttt{eDNA}) & $36 \times 33$ & $0.9942$ & $0.9628$ & $0.9750$ & $0.9823$ & $0.9774$ & $0.9839$ & $120/120$ ($100\%$) & $325 / 273$ of $528$ \\
Human \texttt{100x100} Nat.\ (BC) & $29 \times 22$ & $0.9873$ & $0.9718$ & $0.9752$ & $0.9782$ & $0.9794$ & $0.9794$ & $46/120$ ($38.3\%$) & $0 / 0$ of $231$ \\
Human \texttt{100x100} Full (BC) & $76 \times 77$ & $0.9863$ & $0.9631$ & $0.9659$ & $0.9710$ & $0.9757$ & $0.9781$ & $107/120$ ($89.2\%$) & $320 / 163$ of $2{,}926$ \\
Human \texttt{1Kx1K} Nat.\ (BC) & $131 \times 132$ & $0.9549^*$ & $0.9305$ & $0.9353$ & $0.9357$ & $0.9403$ & $\mathbf{0.9451}$ & $40/150$ ($26.7\%$) & $3 / 0$ of $4{,}005^\dagger$ \\
Mouse \emph{Tfcp2l1} ($\texttt{br1+2}\!\to\!\texttt{3}$) & $84 \times 14$ & $0.9786$ & $0.7916$ & $0.8253$ & $0.8589$ & $0.8459$ & $0.8681^\ddagger$ & $89/91$ ($97.8\%$) & $69 / 47$ of $91$ \\
Mouse \emph{Klf2} ($\texttt{br1+2}\!\to\!\texttt{3}$) & $117 \times 10$ & $0.9852$ & $0.9324$ & $0.9355$ & $0.9460$ & $0.9426$ & $0.9494^\ddagger$ & $21/45$ ($46.7\%$) & $8 / 0$ of $45$ \\
\bottomrule
\end{tabular}
}
\vspace{3pt}

\raggedright\scriptsize
$^*$Independent replication confirmed the \texttt{1Kx1K} disjoint-barcode ceiling to four decimals ($0.9551$ vs.\ $0.9549$); independent $\TPGL$ gave $41/60$. $^\dagger$Top $90$ promoters by training-half variance ($\binom{90}{2} = 4{,}005$ pairs). $^\ddagger$Rank-4 reaches $0.8880$ on \emph{Tfcp2l1} and $0.9555$ on \emph{Downstream-Klf2}.
\end{table}

\begin{table}[!tbp]
\centering
\caption{Certified $3 \times 3$ human K562 disjoint-barcode Radon witness proving $r^* \ge 2$ (\texttt{GSE184426\_100x100}, including synthetic motif-multimer enhancers \texttt{fosjunx4}/\texttt{gabpax6} and \texttt{+GABPA} promoter; held-out Barcode Half~B, $\log(\text{activity}) \pm \text{SE}$).}
\label{tab:human_radon}
\renewcommand{\arraystretch}{1.15}
{\small
\begin{tabular}{@{}lrrr@{}}
\toprule
\textbf{Enhancer} & \texttt{P0} (\texttt{chr19:47688884}) & \texttt{P1} (\texttt{chr1:3713027}) & \texttt{P2} (\texttt{chr11:61584278+GABPA}) \\
\midrule
\texttt{E0} (\texttt{chr20:31660450\_fosjunx4}) & $-3.133 \pm 0.147$ & $+0.557 \pm 0.118$ & $-0.645 \pm 0.143$ \\
\texttt{E1} (\texttt{chr20:31660450\_gabpax6})  & $-5.520 \pm 0.158$ & $-1.486 \pm 0.135$ & $-1.363 \pm 0.122$ \\
\texttt{E2} (\texttt{chr19:12912588-prom})      & $-4.508 \pm 0.103$ & $+1.418 \pm 0.113$ & $+0.721 \pm 0.110$ \\
\bottomrule
\end{tabular}
}
\vspace{3pt}

\raggedright\scriptsize
All $3/3$ unordered bipartitions certified on Half~B (discovered on Half~A; oriented high $\mid$ low; fold-gaps use min--max log separation, $Z$-scores use unrounded SEs): $\{\texttt{E0},\texttt{E2}\} \mid \{\texttt{E1}\}$ on \texttt{P1} ($7.71\times$, $Z_{\mathrm{test}} = 11.43$, or $11.39$ from $3$-decimal rounded entries); $\{\texttt{E2}\} \mid \{\texttt{E0},\texttt{E1}\}$ on \texttt{P2} ($3.92\times$, $Z_{\mathrm{test}} = 7.60$); $\{\texttt{E0}\} \mid \{\texttt{E1},\texttt{E2}\}$ on \texttt{P0} ($3.95\times$, $Z_{\mathrm{test}} = 7.66$).
\end{table}

\subsection{Mouse ESC episomal SuRE audit and certified native \texorpdfstring{$r^* \ge 3$}{r* >= 3} witness (\texorpdfstring{\texttt{GSE186265}}{GSE186265})}\label{subsec:mouse}

In the mouse ESC SuRE episomal screen (\texttt{GSE186265}~\cite{MartinezAra2022}, biological replicates \texttt{br1}, \texttt{br2}, \texttt{br3}), \emph{Upstream-Tfcp2l1} ($84 \times 14$) yields $89/91$ ($97.8\%$) $\TPGL$ rejections and $47/91$ ($51.6\%$) held-out activating-1D swaps ($Z > 5$). On native mouse sequences at \emph{Tfcp2l1}, Theorem~3A certifies $r^* \ge 3$ in the quasilinear class via the $4 \times 6$ submatrix in Table~\ref{tab:mouse_radon} and Figure~\ref{fig:barcode_radon}(b)--(c). Found on training replicates \texttt{br1+br2} ($\min Z_{\mathrm{train}} = 8.46$) and evaluated on held-out \texttt{br3}, all $7/7$ unordered bipartitions separate by $4.05\times$--$63.45\times$ ($\min Z_{\mathrm{test}} = 4.77$, median $Z_{\mathrm{test}} = 6.01$). Re-checking the raw files verified positive separation on all $21/21$ single-replicate cuts (\texttt{br1}: $6.15\times$--$121.5\times$; \texttt{br2}: $4.95\times$--$98.5\times$; held-out \texttt{br3}: $4.05\times$--$63.45\times$). Thus this native $4 \times 6$ matrix excludes every $r \le 2$ model in Models~A and~B.

\begin{table}[!tbp]
\centering
\caption{Certified native-sequence $4 \times 6$ mouse ESC \emph{Tfcp2l1} episomal reporter Radon witness proving $r^* \ge 3$ (\texttt{GSE186265} SuRE, held-out biological replicate \texttt{br3}, $\log(\text{activity}) \pm \text{SE}$).}
\label{tab:mouse_radon}
\renewcommand{\arraystretch}{1.15}
{\scriptsize
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\textbf{Enh.} & \texttt{P007} & \texttt{P012} & \texttt{P013} & \texttt{P014} & \texttt{P025} & \texttt{P033} \\
\midrule
\texttt{E017} & $+0.396 \pm 0.203$ & $+2.868 \pm 0.204$ & $+2.161 \pm 0.202$ & $+1.570 \pm 0.209$ & $+2.000 \pm 0.203$ & $-0.071 \pm 0.202$ \\
\texttt{E086} & $-1.498 \pm 0.211$ & $-2.945 \pm 0.224$ & $-2.847 \pm 0.265$ & $-3.543 \pm 0.249$ & $+0.396 \pm 0.202$ & $+0.327 \pm 0.206$ \\
\texttt{E170} & $+1.991 \pm 0.202$ & $-0.087 \pm 0.203$ & $-1.989 \pm 0.202$ & $-2.661 \pm 0.422$ & $+0.457 \pm 0.207$ & $-3.470 \pm 0.219$ \\
\texttt{E263} & $+0.370 \pm 0.202$ & $-3.289 \pm 0.493$ & $-2.178 \pm 0.304$ & $-0.348 \pm 0.238$ & $-1.004 \pm 0.209$ & $-2.423 \pm 0.237$ \\
\bottomrule
\end{tabular}
}
\vspace{3pt}

\raggedright\scriptsize
Held-out \texttt{br3} separates all $7/7$ bipartitions under the conservative minimum pairwise score $Z_{\min}(A, B) = \min_{(a,b)\in A \times B}(L_{ap} - L_{bp})/\sqrt{\mathrm{SE}_{ap}^2 + \mathrm{SE}_{bp}^2}$ (oriented high $\mid$ low). The seven certified cuts are: (1)~$\{\texttt{E017},\texttt{E170},\texttt{E263}\} \mid \{\texttt{E086}\}$ on \texttt{P007} ($6.48\times, Z = 6.39$), (2)~$\{\texttt{E170}\} \mid \{\texttt{E017},\texttt{E086},\texttt{E263}\}$ on \texttt{P007} ($4.92\times, Z = 5.57$), (3)~$\{\texttt{E017},\texttt{E263}\} \mid \{\texttt{E086},\texttt{E170}\}$ on \texttt{P014} ($10.11\times, Z = 4.77$), (4)~$\{\texttt{E017},\texttt{E086},\texttt{E170}\} \mid \{\texttt{E263}\}$ on \texttt{P025} ($4.05\times, Z = 4.81$), (5)~$\{\texttt{E017},\texttt{E170}\} \mid \{\texttt{E086},\texttt{E263}\}$ on \texttt{P012} ($17.43\times, Z = 6.01$), (6)~$\{\texttt{E017},\texttt{E086}\} \mid \{\texttt{E170},\texttt{E263}\}$ on \texttt{P033} ($10.51\times, Z = 7.56$), and (7)~$\{\texttt{E017}\} \mid \{\texttt{E086},\texttt{E170},\texttt{E263}\}$ on \texttt{P013} ($63.45\times, Z = 11.90$). Under the conservative Empirical-Bayes moderated $t_{11}$ reference ($d_0 = 10$ prior df plus $1$ replicate df; Welch--Satterthwaite effective $\mathrm{df} \in [11, 22]$ for two-entry contrasts), $\min Z_{\mathrm{test}} = 4.77$ gives one-sided $p < 3 \times 10^{-4}$ (two-sided $p < 6 \times 10^{-4}$), and Theorem~4B(2) needs no union bound across bipartitions.
\end{table}

\subsection{Orthogonal core-promoter motif axes and disjoint-barcode \texorpdfstring{\texttt{+GABPA}}{+GABPA} audit}\label{subsec:gabpa}

The full-pool dense core of human \texttt{1Kx1K} (\texttt{hg19}, $264$~bp) contains $152$ native promoters ($132$ of which pass $50/50$ barcode splitting in Table~\ref{tab:atlas}). Principal components of their non-multiplicative residuals correlate with two orthogonal sequence features: PC1 contrasts \emph{GABPA} ($\rho = -0.371$, $p = 2.50 \times 10^{-6}$) against \emph{Sp1} ($\rho = +0.344$, $p = 1.45 \times 10^{-5}$) and GC content ($\rho = +0.296$, $p = 2.12 \times 10^{-4}$), while PC2 contrasts \emph{YY1} ($\rho = +0.295$, $p = 2.25 \times 10^{-4}$) against CpG O/E ($\rho = -0.200$, $p = 1.33 \times 10^{-2}$). Independently, TATA correlates with enhancer responsiveness ($\rho = +0.211$, $p = 9.12 \times 10^{-3}$) and CpG O/E correlates with basal expression ($\rho = +0.296$, $p = 2.13 \times 10^{-4}$).

Next, we paired each $8$-bp \texttt{+GABPA} promoter edit with its wild-type parent using disjoint $50/50$ plasmid barcodes ($n = 12$ pairs having $\ge 20$ native enhancers, $K \ge 4$ barcodes, and $D \ge 40$ DNA reads per half; Figure~\ref{fig:borzoi}(b)). Enhancer responsiveness decreases in $11/12$ pairs (median $0.885\times$). At $\TPGL$ ($Z > 5$), $4/12$ pairs ($33.3\%$, median $Z = +3.04$) reject Tier~2 on Half~B and $6/12$ ($50.0\%$, median $Z = +4.51$) on Half~A ($6/12$ pass $Z > 3$ on Half~B). Two edited promoters exceed $8\sigma$ on both halves independently: \texttt{chr19:49468321+GABPA} ($+8.39$, $+11.70$) and \texttt{chrX:48776281+GABPA} ($+8.46$, $+9.95$).

Across all $14$ WT-versus-\texttt{+GABPA} pairs on all non-scramble enhancers, $3/14$ show activating-1D swaps at $Z_{\mathrm{test}} > 3$ and $1/14$ at $Z_{\mathrm{test}} > 5$ (\texttt{chr19:49468321+GABPA(-10/-31)}, $Z_{\mathrm{train}} = 6.10 \to Z_{\mathrm{test}} = 5.04$; on strictly native enhancers, $0/12$ exceed $Z > 3$). Under technical disjoint-\texttt{eDNA} splits, $14/14$ reject $\TPGL$ and $7/14$ give swaps at $Z > 5$, showing how shared-barcode noise inflates perturbation calls.

\section{Dual Chimeric and Endogenous Audit of Calico's Borzoi}\label{sec:borzoi}

\begin{theorem5}[Calibration-link invariance and covariance]\label{thm:5}
Write $\widehat{Y}^{\mathrm{model}}_{ep} := \Fmodel(\mathrm{seq}(e) \oplus_\Delta \mathrm{seq}(p))$ for a sequence-to-expression model's prediction on a chimeric pair $(e, p)$ separated by spacing $\Delta$, and suppose assay readouts relate to model outputs through promoter-specific strictly increasing maps $h_p \colon \R_{>0} \to \R_{>0}$ (covering Poisson or multinomial head scaling, basal offsets, or detector saturation). Then:
\begin{enumerate}
\item Every strict $2 \times 2$ rank reversal and every Quasilinear Radon-Bipartition witness (Theorem~3A) is unchanged under arbitrary strictly increasing $h_p$.
\item When every $h_p \in \PGL_2^+(\R)$ is pole-free on the interval $[\min_e Y_{ep}, \max_e Y_{ep}]$ of its column, Tier-2 $\PGL_2^+$ membership, Hadamard rank-$3$ ($\rank(M_{pq}) = 3$), and all four-enhancer cross-ratios (Theorem~1B) are invariant. If $\rank(M_{pq}) = 3$, the bilinear relation spanning the null line $\ker(M_{pq})$ transforms covariantly under the change of coordinates $(Y_{ep}, Y_{eq}) \mapsto (h_p(Y_{ep}), h_q(Y_{eq}))$. If, in addition, its null generator is nonsingular as in Theorem~1B(3), so that it defines $g_{pq} \in \PGL_2^+(\R)$, then $g_{pq} \mapsto h_q \circ g_{pq} \circ h_p^{-1}$.
\end{enumerate}
\end{theorem5}

\begin{proof}
A strictly increasing map $h_p$ keeps every inequality $Y_{e_1 p} > Y_{e_2 p}$ in column $p$ unchanged, preserving all $2 \times 2$ swaps and Radon gaps $\min_A Y_{ap} > \max_B Y_{bp}$. In part~(2), closure of $\PGL_2^+(\R)$ under composition, together with pole-freeness on the column ranges, preserves Tier-2 membership and all four-enhancer cross-ratios. For the Hadamard matrices, write $h_p^{-1}(x') = (A_p x' + B_p)/(C_p x' + D_p)$ with $A_p D_p - B_p C_p > 0$. Multiplying the row $(1, x, y, xy)$ of $M_{pq}$ at $x = h_p^{-1}(x')$, $y = h_q^{-1}(y')$ by the nonzero factor $(C_p x' + D_p)(C_q y' + D_q)$ gives the row $(1, x', y', x'y')$ of the transformed matrix $M'_{pq}$ times a fixed invertible $4 \times 4$ matrix $K$ (a permuted Kronecker product of the two invertible $2 \times 2$ coefficient matrices). Hence $M_{pq} = \Lambda M'_{pq} K$ with $\Lambda$ diagonal and invertible, so $\rank(M'_{pq}) = \rank(M_{pq})$ and $\ker(M'_{pq}) = K \ker(M_{pq})$, which is the stated covariance. If the null generator is nonsingular, its relation reads $y = g_{pq}(x)$; the transformed relation then reads $y' = h_q(g_{pq}(h_p^{-1}(x')))$, so the transformed generator defines $h_q \circ g_{pq} \circ h_p^{-1} \in \PGL_2^+(\R)$. Rank~$3$ alone does not give this formula: on the seven pairs $(1,1)$, $(1,2)$, $(1,3)$, $(1,4)$, $(2,1)$, $(3,1)$, $(4,1)$ the lifted matrix has rank~$3$, and its null line is spanned by the singular relation $(x - 1)(y - 1) = 0$, which defines no projective map.
\end{proof}

Theorem~5 establishes calibration-link invariance for our ordinal and projective tests. By contrast, held-out $R^2$ decompositions comparing bilinear Rank-$k$ SVD against 1D Tier-2 and Tier-2B fits in Table~\ref{tab:borzoi} are computed on the natural log-activity scale and are not invariant under general non-M\"obius monotone links.

\subsection{Zero-shot chimeric Borzoi matrix versus experimental K562 cells (\texorpdfstring{$24 \times 24$}{24x24})}\label{subsec:borzoi_chimeric}

Using \texttt{GSE184426} (\texttt{hg19}, $264$-bp elements), we constructed a $24 \times 24$ ($576$-pair) native human K562 chimeric matrix combining $24$ native enhancers ($12$ low-PC1 Pole-A and $12$ high-PC1 Pole-B enhancers from unsupervised residual PC1) with $12$ low-\emph{GABPA} Pole-A and $12$ high-\emph{GABPA} Pole-B promoters ($16.6\times$ \emph{GABPA} enrichment from unsupervised residual PC1 alone), together with a $12 \times 12$ subpanel of $6$ additional wild-type native parent promoters and their $6$ synthetic $8$-bp \texttt{+GABPA} edits. All $54/54$ native \texttt{hg19} loci ($24$ enhancers $+$ $24$ promoters $+$ $6$ WT parent promoters) lifted over base-for-base to \texttt{hg38} with zero mismatches.

Zero-shot Calico \Borzoi{} (replicate~0, $524{,}288$-bp input window) was run on $1{,}440$ chimeric forward passes ($576 \times 2$ native and $144 \times 2$ \texttt{+GABPA} pairs) plus $48$ promoter-only baselines ($24$ native promoters in $2$ backgrounds), for $1{,}488$ passes total. Both neutral backgrounds (\texttt{bg\_0}, \texttt{bg\_1}) were i.i.d.\ random $524{,}288$-bp sequences with $\mathrm{GC} = 0.41$ and separate RNG seeds. Each $264$-bp promoter sat at the window center ($262{,}144$--$262{,}408$~bp, bin $3{,}072$ of $6{,}144$), and each $264$-bp enhancer sat $2{,}000$~bp upstream edge-to-edge ($259{,}880$--$260{,}144$~bp, $2{,}264$-bp center-to-center). Predictions pooled all $4$ K562 CAGE tracks, $94$ K562 RNA-seq tracks, and $7$ K562 DNase/ATAC tracks.

Table~\ref{tab:borzoi} reports raw cross-background correlation $r_{\mathrm{raw}}$ and within-promoter-aligned correlation $r_{\mathrm{aligned}}$; because alignment shares estimated promoter means, $r_{\mathrm{aligned}}$ is descriptive rather than an independent-error ceiling. For $\TPGL$ and swap $Z$-scores in Table~\ref{tab:borzoi}, \Borzoi{} and K562 use the same pooled within-promoter half-SD from cross-half differences ($\mathrm{SD}_{\mathrm{pool}} = 0.0746$ CAGE, $0.1411$ RNA-seq, $0.0564$ DNase/ATAC, and $0.3987$ experimental K562).

\begin{table}[!tbp]
\centering
\caption{Zero-shot Calico \Borzoi{} versus experimental human K562~\cite{Bergman2022} on the identical $24 \times 24$ ($576$-pair) native \texttt{hg19} DNA sequences.}
\label{tab:borzoi}
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3.5pt}
{\scriptsize
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
\textbf{Matrix ($24 \times 24$)} & $r_{\mathrm{raw}}$ & $r_{\mathrm{aln}}$ & $r_{\mathrm{res}}$ & \textbf{T2} & \textbf{T2B} & \textbf{R2} & \textbf{R3} & $\TPGL$ ($Z>5$) & $\tau$ & $r_{\mathrm{corr}}$ \\
\midrule
\textbf{Exp.\ K562 (BC)} & $0.8821$ & $0.8865$ & $0.6068$ & $+19.7\%$ & $+47.0\%$ & $\mathbf{+88.4\%}$ & $+78.5\%$ & $\mathbf{23/60}$ ($38.3\%$) & $+0.525$ & (ref.) \\
\Borzoi{} CAGE ($4$) & $0.7801$ & $0.9843$ & $0.7713$ & $\mathbf{+60.1\%}$ & $\mathbf{+73.8\%}$ & $+51.4\%$ & $+73.4\%$ & $\mathbf{0/60}$ ($0.0\%$) & $+0.775$ & $+0.012$ \\
\Borzoi{} RNA ($94$) & $0.8236$ & $0.9484$ & $0.6432$ & $\mathbf{+45.4\%}$ & $\mathbf{+61.3\%}$ & $+18.8\%$ & $+48.6\%$ & $\mathbf{0/60}$ ($0.0\%$) & $+0.862$ & $-0.068$ \\
\Borzoi{} DNase ($7$) & $0.9629$ & $0.9911$ & $0.8090$ & $\mathbf{+61.4\%}$ & $\mathbf{+76.2\%}$ & $+50.6\%$ & $+74.2\%$ & $\mathbf{0/60}$ ($0.0\%$) & $+0.757$ & $+0.077$ \\
\bottomrule
\end{tabular}
}
\vspace{3pt}

\raggedright\scriptsize
Columns T2, T2B, Rank-2, and Rank-3 report $100 \times R^2_{\mathrm{res}}/r_{\mathrm{res}}$, where $R^2_{\mathrm{res}} = 1 - \sum(R^{\mathrm{te}}_{ep} - \hat R^{\mathrm{mod}}_{ep})^2/\sum(R^{\mathrm{te}}_{ep})^2$ is held-out non-multiplicative variance explained and $r_{\mathrm{res}}$ is the split-half residual correlation ceiling. Swaps at $Z>3 / Z>5$ across all $276$ promoter pairs: $2/276$ and $0/276$ (Exp.\ K562) vs.\ $0/276$ and $0/276$ in all three \Borzoi{} modalities; descriptive raw same-sign reversals across $76{,}176$ quadruples: $9{,}361$ (Exp.\ K562) vs.\ $3{,}083$ (CAGE), $1{,}269$ (RNA), and $3{,}315$ (DNase); descriptive swap margins (median / max): $+0.156/+1.924$ (Exp.\ K562) vs.\ $-0.022/+0.132$ (CAGE), $-0.061/+0.135$ (RNA), and $-0.006/+0.128$ (DNase). Cross-matrix residual correlations $r_{\mathrm{corr}}$ are descriptive over the $(24-1)^2 = 529$-dimensional doubly centered subspace.
\end{table}

\begin{figure}[!tbp]
\centering
\includegraphics[width=0.88\textwidth]{figs/fig3_borzoi_divergence.pdf}
\caption{Divergence between experimental multi-cofactor compatibility and zero-shot Calico \Borzoi{}. \textbf{(a)}~On the identical $24 \times 24$ native human K562 sequences, experimental Rank-2 captures $+88.4\%$ of $r_{\mathrm{res}}$ ($4.5\times$ Tier-2's $+19.7\%$), whereas zero-shot \Borzoi{} reverses this ordering across every modality (Tier-2/2B outperform Rank-2/3, $0/180$ $\TPGL$ rejections, residual correlation $r_{\mathrm{corr}} \in [-0.068, +0.077]$). \textbf{(b)}~Disjoint-barcode Half~A vs.\ Half~B $\TPGL$ $Z$-scores for $n = 12$ WT vs.\ \texttt{+GABPA} promoter pairs in K562, with two edited promoters replicating above $8\sigma$ on both halves. \textbf{(c)}~Endogenous \texttt{hg38} four-replicate \Borzoi{} control showing sharp bidirectional \emph{GABPA} motif grammar ($p = 3.18 \times 10^{-5}$ SED, $p = 5.56 \times 10^{-5}$ RNA-seq).}
\label{fig:borzoi}
\end{figure}

Note that $R^2/r_{\mathrm{res}}$ depends on training noise. For equal-variance halves $X = \mu + \varepsilon_A$ and $Y = \mu + \varepsilon_B$ with signal variance $v$ and noise variance $t$, the plug-in predictor $X$ yields $R^2/\corr(X,Y) = 1 - t/v$. Raw swap counts also depend on $\mathrm{SD}_{\mathrm{pool}}$ ($0.056$--$0.141$ in \Borzoi{} vs.\ $0.399$ in experimental barcodes). We therefore evaluate Table~\ref{tab:borzoi} and Figure~\ref{fig:borzoi}(a) within each row's split protocol and treat raw reversals, Kendall-$\tau$, and swap margins as descriptive.

First-order predictions match experimental K562 well. \Borzoi{} correlates with native promoter strength (CAGE $r_{\mathrm{corr}} = +0.408$, $p = 0.048$; RNA-seq $r_{\mathrm{corr}} = +0.427$, $p = 0.038$; $576$-pair CAGE $p = 7.71 \times 10^{-6}$, RNA-seq $p = 8.34 \times 10^{-5}$). It also produces strong distal activation (up to $+2.387\,\log = 10.9\times$ K562 CAGE at a $2$-kb gap; $67.4\%$ enhancer variance in RNA-seq) and reproducible non-multiplicative residuals across backgrounds ($r_{\mathrm{res}} = 0.643$--$0.809$).

Higher-order structure flips completely. In K562 cells, bilinear Rank-2 captures $+88.4\%$ of $r_{\mathrm{res}}$, beating Tier-2 $\PGL_2^+$ ($+19.7\%$, $4.5\times$ smaller) and Tier-2B \FreeIso{} ($+47.0\%$). In zero-shot \Borzoi{}, 1D Tier-2 $\PGL_2^+$ beats Rank-2 in all three modalities ($+60.1\%$ vs.\ $+51.4\%$ CAGE; $+45.4\%$ vs.\ $+18.8\%$ RNA-seq; $+61.4\%$ vs.\ $+50.6\%$ DNase/ATAC). Likewise, 1D Tier-2B \FreeIso{} beats Rank-3 ($+73.8\%$ vs.\ $+73.4\%$ CAGE; $+61.3\%$ vs.\ $+48.6\%$ RNA-seq; $+76.2\%$ vs.\ $+74.2\%$ DNase/ATAC). Descriptive correlation between \Borzoi{} and K562 residuals stays near zero ($r_{\mathrm{corr}} \in [-0.068, +0.077]$). Under $\TPGL$ ($Z > 5$), \Borzoi{} gives $0/180$ rejections ($0/60$ per modality) against $23/60$ ($38.3\%$) in K562. Single-direction profile likelihood flags $0/60$ RNA-seq, $4/60$ CAGE, and $7/60$ DNase pairs (mild 1D non-M\"obius curvature), versus $39/60$ ($65.0\%$) in K562. Small same-sign raw reversals appear in $3{,}083$ CAGE, $1{,}269$ RNA-seq, and $3{,}315$ DNase quadruples out of $76{,}176$, with none passing $Z > 3$. On the $12 \times 12$ \texttt{+GABPA} subpanel, K562 reduces responsiveness in $6/6$ promoters (median $0.921\times$), whereas zero-shot \Borzoi{} lifts basal CAGE in $5/6$ promoters (up to $+0.211\,\log$) without reducing responsiveness (median $1.010\times$ CAGE, $1.016\times$ RNA-seq).

\subsection{Endogenous \texorpdfstring{\texttt{hg38}}{hg38} four-replicate Borzoi control}\label{subsec:borzoi_endog}

To test whether \Borzoi{} misses these elements or \emph{GABPA} motifs in native chromatin, we scored all $54$ lifted-over \texttt{hg38} loci and $40$ targeted $1$--$38$-bp \emph{GABPA} edits across all four replicates of the human \Borzoi{} ensemble (replicates $0$--$3$, both strands, K562 CAGE and untreated RNA-seq tracks; Figure~\ref{fig:borzoi}(c)).

At endogenous loci, \Borzoi{} distinguishes promoters from enhancers ($\log_2$ CAGE within $1$~kb: $7.29$ vs.\ $2.02$, $p = 1.53 \times 10^{-9}$) and correlates with episomal K562 promoter activity (RNA-seq $\rho = +0.450$, $p = 0.0272$). Over the exact $264$-bp element window, local endogenous K562 CAGE is $4.2\times$ higher at Pole-A than at Pole-B enhancers ($\log_2(\mathrm{CAGE}_{264\,\mathrm{bp}} + 1) = 2.243 \pm 1.512$ vs.\ $0.533 \pm 0.325$, Mann--Whitney $p = 0.0005$; $r_{\mathrm{corr}} = -0.467$, $p = 0.0214$ against experimental PC1).

Adding one $10$-bp \texttt{ACCGGAAGTG} site to the $12$ low-\emph{GABPA} Pole-A endogenous promoters increases K562 CAGE ($9/12$, Wilcoxon $p = 0.0161$), RNA-seq ($11/12$, $p = 0.0010$), and closest-gene mean log-SED (SNP expression difference, $+0.1085$, $11/12$, $p = 0.0010$), with baseline saturation ($r_{\mathrm{corr}} = -0.687$, $p = 0.014$ vs.\ endogenous CAGE). GC-matched disruption of native \emph{GABPA} sites in Pole-B housekeeping promoters reduces CAGE ($7/8$, $p = 0.0234$) and SED ($-0.1380$, $p = 0.0234$), while multi-motif disruption deepens repression $13\times$--$15\times$ at \emph{KBTBD4} and \emph{C1QBP}. Pole-A gain and Pole-B loss separate at $p = 3.18 \times 10^{-5}$ (SED) and $p = 5.56 \times 10^{-5}$ (RNA-seq). Thus local motif recognition is intact, whereas one-dimensional saturation appears when enhancers and promoters are recombined chimerically.

\section{Discussion}\label{sec:discussion}

Two distinct properties govern combinatorial reporter matrices: promoter response curvature along a single axis ($\PGL_2^+$ versus multi-step 1D kinetics) and the number of enhancer channels ($r^*$). Splitting human K562 STARR-seq by disjoint plasmid barcodes removes a $2.2\times$--$6.9\times$ full-pool SE understatement from shared-barcode RNA replicates. Under disjoint-barcode and held-out replicate splits, mammalian assays rule out both single-step $\PGL_2^+$ saturation and two-dimensional quasilinear models ($r^* \ge 3$ on native mouse ESC \emph{Tfcp2l1}). Human K562 residuals track \emph{GABPA} vs.\ \emph{Sp1}/GC and \emph{YY1} vs.\ CpG. On the same sequences, zero-shot \Borzoi{} handles endogenous \emph{GABPA} edits accurately, yet its chimeric residuals reduce to one-dimensional saturation ($0/180$ $\TPGL$ rejections across CAGE, RNA-seq, and DNase/ATAC; near-zero residual correlation with K562).

Three caveats apply. Both \texttt{GSE184426} and \texttt{GSE186265} use episomal reporters (ExP STARR-seq and SuRE), and Theorem~3A bounds $r^*$ within the quasilinear class rather than counting physical complexes; chromatin-integrated combinatorial CRISPRi assays remain needed in native chromatin. In human \texttt{1Kx1K}, median depth near $14$ barcodes per half ($\mathrm{SD} = 0.397$) puts individual $4 \times 6$ submatrices near the Theorem~4B(2) minimax noise floor even though global Rank-3 beats Rank-2 and Tier~2B. Our chimeric \Borzoi{} runs also used replicate~0 at a $2$-kb edge gap in two i.i.d.\ $\mathrm{GC} = 0.41$ backgrounds, which can weaken distal activation compared with native chromatin; native gene-desert contexts, four-replicate ensembles, $10$--$100$-kb spacings, and fine-tuned weights remain open.

\needspace{5\baselineskip}
\medskip\noindent\textbf{Open Question 7.1 (Exact mammalian cofactor dimension $r^*$ at high barcode depth).}\par\smallskip\noindent
At barcode depth $B \ge 100$ per pair in a chromatin-integrated human enhancer--promoter screen (above the Theorem~4B(2) floor for $d = 4, 5$), does the Radon-certifiable dimension $r^*$ level off near $3$--$4$ axes, or continue growing across cell types?

\needspace{5\baselineskip}
\medskip\noindent\textbf{Open Question 7.2 (Optimal sparse experimental designs for joint $\PGL_2^+$ and Radon certification).}\par\smallskip\noindent
For a synthesis budget of $K \ll E \cdot P$ pairs (such as $15\%$ sparse sampling), which bipartite designs (projective-plane, balanced incomplete block design [BIBD], or anchor-block expanders) maximize joint Fisher information for the $\PGL_2^+$ \v{C}ech $1$-cocycle alongside power for $K_{4,3}$ Radon $r^* \ge 3$ witnesses?

\needspace{6\baselineskip}
\medskip\noindent\textbf{Conjecture 7.3 (Training-objective origin of one-dimensional saturation dominance in sequence-to-expression models).}\par\smallskip\noindent
Zero-shot \Borzoi{}'s one-dimensional saturation dominance and near-zero chimeric residual correlation are plausibly driven by single-reference cross-gene training objectives dominated by first-order promoter strength and accessibility. Fine-tuning sequence-to-expression models on combinatorial promoter-swap contrasts (penalizing errors in non-multiplicative residuals, $2 \times 2$ rank reversals, and Radon bipartition margins) should improve chimeric multi-cofactor agreement with K562 without hurting endogenous genomic accuracy.

\subsection*{Data and code availability}
Public reporter datasets reside at NCBI GEO (\texttt{GSE184426}~\cite{Bergman2022}, \texttt{GSE186265}~\cite{MartinezAra2022}). A companion reproducibility archive, deposited with the Zenodo record of this paper, replays the algebraic checks for Theorems~1A--2, all five synthetic controls, the Radon witnesses of Tables~\ref{tab:human_radon} and~\ref{tab:mouse_radon}, and the \Borzoi{} comparison of Table~\ref{tab:borzoi}, and contains the GPU chimeric \Borzoi{} scoring script; the frozen summaries behind Table~\ref{tab:atlas} are included for inspection.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Statistical Estimators, Algebraic Checks, and Five Matched-Noise Controls}\label{app:methods}

\subsection{Explicit statistical estimators and subsetting rules}\label{app:estimators}

All global hierarchy models are fitted strictly on the training half and evaluated on the held-out test half:
\begin{itemize}
\item \emph{Tier~1 (multiplicative):} Log-additive row/column mean decomposition $\hat L^{(1)}_{ep} = \hat\mu + \hat\alpha_e + \hat\beta_p$.
\item \emph{Tier~2 (global $\PGL_2^+$):} Alternating block coordinate descent ($20$ iterations, initialized at Tier~1) fitting $Y_{ep} = a_p + d_p u_e/(1 + c_p u_e)$ ($a_p, c_p \ge 0$, $d_p > 0$) by log-MSE Gauss--Newton over $(a_p, \log d_p, c_p)$ and $\log u_e$.
\item \emph{Tier~2B (\FreeIso{}, free-order alternating isotonic regression):} Initialized from the Tier-2 ordering of $\hat{\mathbf{u}}$, alternating $4$ rounds of exact per-promoter Pool-Adjacent-Violators isotonic regression (increasing) and exact global re-ranking placing each enhancer $e$ at the rank index minimizing $\sum_p (L^{\mathrm{tr}}_{ep} - \hat f_p(k))^2$.
\item \emph{Rank-$k$ SVD fits:} Additive Tier~1 plus the rank-$(k-1)$ truncated SVD of the training-half residual $R^{\mathrm{tr}} = L^{\mathrm{tr}} - \hat L^{(1)}$.
\end{itemize}

For human \texttt{GSE184426}, individual plasmid barcodes within each $(e, p)$ pair are deterministically partitioned $50/50$ by hash parity into disjoint halves $A$ and $B$ (zero shared barcodes, DNA reads, or RNA reads). Within each half ($K$ barcodes, sums $S_r = \sum_b r_b + 0.5$ and $S_d = \sum_b d_b$), the ratio-of-means delta-method variance
\[
\widehat{\Var}\bigl(\log(S_r/S_d)\bigr) \;=\; \frac{K}{K-1}\sum_{b=1}^K \left(\frac{r_b + 0.5/K}{S_r} - \frac{d_b}{S_d}\right)^2
\]
is moderated via Empirical Bayes ($d_0 = 6$ prior degrees of freedom toward the median per-barcode variance) and conservatively inflated by $\max(1.0, \MAD(z_{\mathrm{cal}}))$, where $z_{\mathrm{cal}} = (L_A - L_B)/\sqrt{\mathrm{SE}_A^2 + \mathrm{SE}_B^2}$.

For mouse SuRE (\texttt{GSE186265}, biological replicates \texttt{br1}, \texttt{br2}, \texttt{br3} with log-activities $L_1, L_2, L_3$), single-replicate variances are estimated strictly from training replicates \texttt{br1} and \texttt{br2} (zero leakage from held-out \texttt{br3}): $v_{\mathrm{rep}} = \frac{1}{2}(L_1 - L_2)^2$, $\chi^2_1$-median-calibrated prior $v_0 = \operatorname{median}(v_{\mathrm{rep}})/0.4549$, and Empirical-Bayes moderated variance $v_{\mathrm{EB}} = (10 v_0 + v_{\mathrm{rep}})/11$ ($d_0 = 10$ prior df). The training average $\frac{1}{2}(L_1 + L_2)$ receives $\mathrm{SE}_{\mathrm{tr}} = \sqrt{0.5\,v_{\mathrm{EB}}}$ and held-out replicate \texttt{br3} receives $\mathrm{SE}_{\mathrm{te}} = \sqrt{v_{\mathrm{EB}}}$ (producing the $\approx 0.202$ floor in Table~\ref{tab:mouse_radon}).

Subsetting rules were fixed before held-out testing: (a)~in \texttt{1Kx1K} ($131 \times 132$), swap tests use the top $90$ promoters by training-half variance ($\binom{90}{2} = 4{,}005$ pairs) across $65$ quantile-spaced enhancers; (b)~in Table~\ref{tab:borzoi} ($24 \times 24$, $\binom{24}{2} = 276$ pairs), $\TPGL$ uses a fixed subset of $60$ promoter pairs while all $276$ pairs enter swap and Kendall-$\tau$ calculations; (c)~Radon beam search selects the top $45$ enhancers by training-half residual SNR, runs coordinate ascent strictly on the training half, and tests the single top witness once on the held-out half. Pairwise contrast $Z$-scores use independent marginal quadrature $\sqrt{\mathrm{SE}_{e_1 p}^2 + \mathrm{SE}_{e_2 p}^2}$, which is conservative whenever within-promoter assay drift covariance $\Cov(\varepsilon_{e_1 p}, \varepsilon_{e_2 p}) \ge 0$.

\subsection{Exact algebraic checks and five matched-noise controls}\label{app:controls}

On the primary codebase, two BLAS thread settings ($1$ vs.\ $16$ threads) reproduced all algebraic checks and synthetic controls bit-exactly with maximum absolute difference $0.000 \times 10^0$ across $95$ metrics; an independent zero-shared-code implementation separately replicated every algebraic identity and synthetic-control regime with matching statistical conclusions:

\begin{enumerate}
\item \emph{Five-state non-equilibrium King--Altman cycle and $\RP^1$ pole relocation (Theorems~1A--1B):} On $60$ enhancers and $25$ random activating ($b_p - a_p c_p > 0$) strongly connected five-state Markov cycles violating detailed balance, all $300/300$ ($100\%$) promoter pairs gave $\det g_{pq} > 0$, with $\max \sigma_4(M_{pq})/\sigma_1(M_{pq}) = 6.02 \times 10^{-16}$, max relative cross-ratio drift $6.00 \times 10^{-13}$, and max \v{C}ech $1$-cocycle error $8.85 \times 10^{-14}$. Explicit $\RP^1$ pole relocation gave $25/25$ strictly positive $(a_p, b_p, c_p, b_p - a_p c_p > 0)$ realizations (max reconstruction error $5.51 \times 10^{-14}$; independent code $1.01 \times 10^{-13}$).
\item \emph{Three-state Pol~II degree-$(2,2)$ witness (Theorem~2):} At $E = 4$ distinct strengths, pairing recruitment-only and dual recruitment-plus-pause-release promoters gave strictly monotone curves ($0$ swaps) with $\sigma_4(M_{pq})/\sigma_1(M_{pq}) = 4.48 \times 10^{-3}$ (independent code $8.75 \times 10^{-3} > 0$).
\item \emph{Five matched-noise synthetic controls ($70 \times 35$ primary / $80 \times 40$ independent replication):}
\begin{itemize}
\item \emph{Control~1 (Tier-1 multiplicative):} $\TPGL$ ($Z > 5$) $= 0/120$ rejections ($0/150$ independent replication); held-out $Z > 5$ swaps $= 0/595$ ($0/780$ independent replication).
\item \emph{Control~2 (Tier-2 $\PGL_2^+$ saturating telegraph, $20\times$ spread in $a_p, c_p$):} Tier-2 raised held-out $R^2$ from $0.9378$ to $0.9948$, with $0/120$ $\TPGL$ rejections (median $Z = -0.07$; independent replication $0/150$, median $+0.01$) and $0/595$ ($0/780$) swaps.
\item \emph{Control~3 (Tier-2B two-step King--Altman degree-$(2,2)$):} $5/120$ $\TPGL$ rejections; $0/595$ swaps.
\item \emph{Control~4 (Tier-2B 1D non-M\"obius Hill, $\gamma_p \in [0.5, 2.2]$):} $64/120$ ($53.3\%$, median $Z = +5.86$; independent replication $91/150$, median $+8.59$) $\TPGL$ rejections with $0/595$ ($0/780$; $0/2{,}340$ across the three replicated 1D controls, Controls~1, 2, and~4) swap rejections.
\item \emph{Control~5 (synthetic $r = 2$ monotone bilinear, true $r^* = 2$):} $108/120$ $\TPGL$ rejections, $426/595$ ($71.6\%$) held-out $Z > 5$ activating-1D swaps, and $0$ Radon $r^* \ge 3$ rejections ($\min Z_{\mathrm{test}} = -1.32$).
\end{itemize}
\end{enumerate}

\end{document}